\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\numberwithin{equation}{section}
\title[Prescribed collapse for Einstein--Vlasov]{Prescribing black hole mass fractions in spherical Einstein--Vlasov collapse}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\[3pt]{\normalfont\small Nth Research Collective}}

\date{December 28, 2026}
\hypersetup{pdfauthor={Ian D'Ambrosio},
  pdftitle={Prescribing black hole mass fractions in spherical Einstein–Vlasov collapse}}
\begin{document}
\begin{abstract}
For the spherically symmetric Einstein--Vlasov system, we prescribe the
final black hole mass fraction at any finite set of distinct positive amplitudes.
We construct one smooth inward distribution of massive particles and
multiply it by each amplitude. The fractions can take arbitrary values
in $[0,1]$, with dispersion at zero and capture of every particle at one.
Thus adding matter can prevent a black hole from forming.
The particles start far out in narrow speed bands. A change in amplitude
changes which band, if any, reaches small radii together.
We control the arrival times through crossings and determine the final
mass on a finite null segment.
\end{abstract}
\maketitle

\section{One distribution at several amplitudes}
Can an increase in the initial density prevent collapse, even if all the
particles move inward? In spherical symmetry the answer depends on when
the particles reach the centre's vicinity. Gravity changes their relative
arrival times even during the long part of the flight where the field is weak.
We arrange that one group arrives together at a chosen density and spreads
out at other densities. Different groups can play this role at different
densities.

We use the four-dimensional Einstein--Vlasov system with $G=c=1$ and
zero cosmological constant. We assume one asymptotically flat end and
one uncharged species of rest mass one. On a polar initial slice the angular second fundamental form
vanishes. Write $r$ for areal radius, $w$ for radial momentum in the
orthonormal frame and $L$ for squared angular momentum. Put
$E(r,w,L)=(1+w^2+L/r^2)^{1/2}$. We vary only the multiplier in
\begin{equation}\label{ray}
 f_A=A f_{*,T},\qquad
 m_A(r)=4\pi^2 A\int_0^r\int_{\mathbb R}\int_0^\infty
 E(s,w,L)f_{*,T}(s,w,L)\,dL\,dw\,ds .
\end{equation}
Here $m_A$ is the initial Hawking mass. The constraints determine the
radial metric and extrinsic curvature. The proper volume changes, but
the energy density, pressures and inward current at fixed $r$ scale
linearly with $A$.

By dispersion we mean future causal geodesic completeness without a black
hole. We also require every occupied particle to become outgoing with at
least linear radial growth and the flat vacuum core to expand to infinity.
By collapse we mean formation of a strictly future trapped sphere with
complete future null infinity. Write $M$ for ADM mass and
$M_{\rm BH}=\tfrac12\lim_{\mathcal H^+}r$ for final black hole mass, with $M_{\rm BH}=0$
in dispersion.

\begin{theorem}\label{prescribe}
Fix a compact interval $I\subset(0,\infty)$, $0<\varepsilon<1/10$ and
$M_{\rm ref}>0$. At distinct $A_1,\ldots,A_N\in I$ prescribe arbitrary
$\xi_1,\ldots,\xi_N\in[0,1]$. There exist $0<k<K<\infty$ such that
for every sufficiently large $T$ there is
one smooth nonnegative compactly supported profile in \eqref{ray} with
\[
 M(A)=A M_{\rm ref}\quad(A\in I),\qquad
 M_{\rm BH}(A_j)=\xi_j M(A_j)\quad(1\le j\le N).
\]
Zeros give dispersion. Positive values give collapse with an expanding
Schwarzschild neighbourhood of the late horizon. At value one every
particle enters the black hole.

For all $A\in I$ the initial data are regular on $\mathbb R^3$ and
asymptotically flat, without trapped or marginal round spheres. The past
is dispersive and causally geodesically complete. Initially $\sup 2m/r\to0$
uniformly. The support satisfies
\begin{equation}\label{shell}
 T<r<(1+\varepsilon)T,\qquad -1<w/E<-1+\varepsilon,\qquad 1<L<2.
\end{equation}
One can restrict $L$ to fixed interior bounds. Momentum stays bounded
on the initial supports independently of $T$, with largest to smallest
energy ratio less than $1+\varepsilon$.

Put $P=\{A_j:\xi_j>0\}$ and take distance to the empty set as infinity.
The same profile satisfies both implications for every $A\in I$:
\begin{enumerate}
\item If $A_j\in P$ and $|A-A_j|\log T\le k$, collapse occurs with
$M_{\rm BH}/M=\xi_j+o(1)$ uniformly as $T\to\infty$. At $\xi_j=1$ the whole
window gives full capture.
\item If $\operatorname{dist}(A,P)\log T\ge K$, dispersion occurs and
$\sup 2m/r<\varepsilon$ over the entire spacetime. This supremum tends
to zero whenever $\operatorname{dist}(A,P)\log T\to\infty$ as $T\to\infty$.
\end{enumerate}
\end{theorem}

In particular, set all positive fractions equal to one. Each inner
window then gives $M_{\rm BH}=M$ and capture of every particle, even when
there are several windows. Any finite list of positive amplitudes
fits in a compact interval of $(0,\infty)$.

For example, at amplitudes $1,2,3,4,5$ one can obtain fractions
$1,0,1,1/2,1/2$. Doubling the first density prevents collapse.
The two equal halves require separate control: removing any positive
mass from a fixed list of captured groups strictly decreases its mass.
We instead change which group escapes. The construction uses large radii
and narrow speed intervals. We give no explicit lower threshold for $T$
and draw no conclusions about typical data or cosmic censorship.

\begin{theorem}\label{stable}
Fix $I,\varepsilon,M_{\rm ref}$ as in Theorem~\ref{prescribe}.
For any nonempty finite $P\subset I$, prescribe one at every point of $P$.
Choose $k,K$ as in that theorem for this prescription, taking $K$
large enough for both theorems. Increasing $K$ only shrinks the outer set.
For each sufficiently large fixed $T$ there is a common
compact support box satisfying \eqref{shell}. In the relative $C^\infty$
topology of nonnegative spherical profiles supported there, a neighbourhood
of the constructed profile retains the past conclusions on $I$, collapse
with $M_{\rm BH}>(1-\varepsilon)M$ on the closed inner windows and dispersion with
the strict compactness bound on the closed outer set. One can choose a
profile positive throughout the box interior. We do not assert exact full
capture for these perturbations.
\end{theorem}

\subsection*{Relation to threshold collapse}
Rein, Rendall and Schaeffer \cite{RRS} varied the amplitude of a fixed
distribution numerically. Their examples suggested a mass gap at the
onset of collapse. Andr\'easson and Rein \cite{AR06} numerically evolved
multiples of steady states and observed collapse, dispersion and oscillations.
Olabarrieta and Choptuik \cite{OC} also found
numerical evidence for a positive minimum black hole mass in each
family they studied. Akbarian and Choptuik \cite{AC} found similar
behavior for massless particles. A mass gap at one threshold does
not tell us whether the same family crosses another threshold.
Our question concerns the order of the outcomes, not the limiting mass
at an individual transition. We do not describe the transition between
the inner and outer windows.

The small-data theory of Rein and Rendall \cite{RR,RRerr} and the
collapse constructions of Andr\'easson, Kunze and Rein \cite{AKR}
address opposite regimes. Separate examples of dispersion and collapse
do not suffice here. Even examples with the same enclosed mass function
can have different momentum distributions, as in Hong \cite{Hong}.
We keep the distribution in $(r,w,L)$ fixed up to one factor.

There are important distinctions even within collapse. Andr\'easson
and Rein \cite[Theorem~2.2]{AR1} treat asymptotic capture with unbounded
radial momentum support. Their compact shell around a static central state
\cite[Theorems~4.1 and~5.2, Corollary~5.3]{AR2} gives trapping and a
future-complete event horizon at $r=2M$ in the late Schwarzschild region.
Sta\'nczy and Bors \cite{SB} obtain trapping from rest for nearly trapped data.
Andr\'easson \cite[Theorem~1]{A12} constructs black holes with a
complete regular past. We need to track which particles escape and
how much mass they carry at each of several amplitudes. For this reason
we compute the mass across a late incoming null ray.

For the scalar field, Luk, Oh and Yang \cite[Theorem~1.2]{LOY}
approximate any pair of initial and final Bondi masses $M_i\ge M_f>0$
to arbitrary accuracy. Here we prescribe several horizon mass fractions
at once by varying the amplitude of one massive particle distribution.

Kehle and Unger \cite[Theorem~1]{KU} construct threshold families
for charged matter, including massive particles. Here the particles
are neutral. The change of arrival order comes from the gravitational
delay accumulated during infall. We use the geometric development and
extension results of Dafermos and Rendall \cite{DR}. For stability we
adapt the argument of Dafermos \cite{Daf} to bound the horizon radius
by twice the ADM mass. The exact fractions
require a separate identification of the late horizon.

\section{How to prescribe equal mass fractions}
Measure initial groups by their share of the integral in \eqref{ray} at
infinity, not by particle number. List the distinct positive fractions
in decreasing order $p_1>\cdots>p_d$. Set
\[
 U_i=p_i+\nu\mathbf1_{\{p_i<1\}},\qquad U_{d+1}=0.
\]
For $d>0$ take $\nu>0$ small enough that $1\ge U_1>\cdots>U_{d+1}$,
with $U_1<1$ if $p_1<1$.
Plan successive groups of shares $U_i-U_{i+1}$ preceded, if necessary,
by a group of share $1-U_1$. For $d=0$ use only this preliminary group
of share one.

Each amplitude with $\xi_j=p_i$ gets a main speed band in group $i$.
If $0<\xi_j<1$, give it also an auxiliary band of share $x_j$.
Let $J$ index these interior targets and vary $x$ over
$Q=[\nu/2,3\nu/2]^J$. All group shares with main bands have positive
limits as $\nu\downarrow0$. Thus we can give the main bands small fixed
positive shares and still reserve more than half of each group for a slower
background, uniformly on $Q$.

The dynamical assertion needed below is the following. The data satisfy
the initial and past conclusions and the outer dispersion estimate uniformly
on $Q$. In window $j$ the main band $j$ forms a trapped sphere. All earlier
groups escape. In its own group only auxiliary band $j$, if present,
escapes. All remaining particles enter the hole. The late vacuum mass
equals $M_{\rm BH}$, and $M_{\rm BH}=M$ when none escape. For $j\in J$ the escaping mass
fraction $1-M_{\rm BH}/M$ differs from the initial share of the escaping labels by
$o(1)$ uniformly in $x$ and throughout the window. At $A_j$ the ratio
$M_{\rm BH}/M$ depends continuously on $x$.

\begin{proof}[Deduction of Theorem~\ref{prescribe} from this assertion]
For $j\in J$ the initial escaping share is $1-U_i+x_j$. Hence throughout
window $j$,
\[
 M_{\rm BH}/M=\xi_j+\nu-x_j+e_j(A,x,T),\qquad \sup|e_j|\longrightarrow0.
\]
For the two halves in the example the earlier share is $1/2-\nu$ in
both windows. At amplitude $4$ the auxiliary band of share $x_4$
escapes and that of share $x_5$ falls in. At amplitude $5$ they
exchange roles. On the face $x_j=\nu/2$ the error in the target
fraction is positive once $\sup|e_j|<\nu/2$. On $x_j=3\nu/2$ it is
negative, regardless of the other shares.
Even if every error depends on every coordinate, the continuous map
\[
 x\longmapsto x+\big((M_{\rm BH}/M)(A_j,x)-\xi_j\big)_{j\in J}
\]
sends $Q$ into itself once every error is less than $\nu/2$ in absolute
value. At a Brouwer fixed point the prescribed equalities hold and each
$x_j=\nu+o(1)$. Substitution gives the uniform window estimate. If $J$
is empty no adjustment is needed. A target one belongs to the first
group with no earlier mass or auxiliary band, so capture is exact.
If several targets equal one, they share that group. At each of their
amplitudes the other main bands arrive after the selected band.
All zero targets lie in the outer set for large $T$ by finiteness and
distinctness, including when $P$ is empty.
\end{proof}

\section{Estimates before trapping}
The force in polar coordinates contains the local matter current. This
current can become large when shells meet. We add an integral of the
current to the particle rapidity. The new force depends on integrals of
the matter, even during crossings.

Write the metric as $-e^{2\mu}dt^2+e^{2\lambda}dr^2+r^2d\omega^2$
with $\mu(t,\infty)=0$. Set $c=e^{\mu-\lambda}$ and $V=w/E$.
Use the measure $dm=4\pi^2 Ef\,dr\,dw\,dL$ on phase space, so that
$m(r)=\int_{s\le r}dm$ with $s$ the integration radius. Define
\[
 4\pi r^2(\rho,j,p,2p_T)=4\pi^2\int Ef(1,V,V^2,L/(r^2E^2))\,dw\,dL.
\]
The time and radial Einstein equations and the geodesic equations give
\begin{align}
 e^{-2\lambda}&=1-2m/r, &\mu_r&=e^{2\lambda}(m/r^2+4\pi rp),\label{constraints}\\
 \lambda_t&=-4\pi r e^{\lambda+\mu}j=:q, &\dot r&=cV,\label{current}\\
 \dot w&=-qw-c\mu_r E+cL/(r^3 E), &\dot L&=0.\label{force}
\end{align}
The distribution is constant along this phase field $X$. Its divergence
is $-q-cV\lambda_r$, since the two derivatives of the angular terms
cancel. Thus $d\mathcal N=4\pi^2 e^\lambda f\,dr\,dw\,dL$ travels with
the labels, whereas $dm=e^{-\lambda}E\,d\mathcal N$ changes weight.

\subsection{A corrected rapidity}
Set $a=c\mu_r$, $b=c^{-1}\lambda_t$, $\ell^2=1+L/r^2$ and
$w=\ell\sinh\theta$. Then $V=\tanh\theta$. Put
\[
 J=-\int_r^\infty b(t,s)\,ds,\qquad \Theta=\theta+J.
\]
Differentiating $w$ in \eqref{force} gives
$\dot\theta=-a-b\dot r+cL/[r(r^2+L)]$. The moving endpoint cancels
the term $-b\dot r$. Since $a$ vanishes at infinity,
\begin{equation}\label{curl}
 \dot\Theta=\frac{cL}{r(r^2+L)}+\int_r^\infty (a_s-b_t)\,ds,
 \quad a_r-b_t=e^{\mu+\lambda}\left[4\pi(\rho-p+2p_T)-\frac{2m}{r^3}\right].
\end{equation}
Indeed the angular Einstein equation reads
\[
 8\pi p_T=e^{-2\lambda}[\mu_{rr}+(\mu_r-\lambda_r)(\mu_r+1/r)]
 -e^{-2\mu}[\lambda_{tt}+\lambda_t(\lambda_t-\mu_t)].
\]
Subtract $e^{-2\lambda}(\mu_r-\lambda_r)/r$ and use
$e^{-2\lambda}\lambda_r=4\pi r\rho-m/r^2$ to obtain the second identity.

For $i=1,2$ define
\[
 B_i(r)=\int\frac{dm}{\max(r,s)^i}=i\int_r^\infty m(s)s^{-i-1}\,ds.
\]
The equality follows by exchanging integrations. If $2m(s)/s\le1-\kappa$
for $s\ge r$ with $\kappa>0$, then
\begin{equation}\label{moments}
 |J|+\lambda-\mu+1-c\le C_\kappa B_1(r),\qquad
 \int_r^\infty|a_s-b_t|\,ds\le C_\kappa B_2(r).
\end{equation}
These follow by integrating \eqref{constraints}--\eqref{current} and
\eqref{curl}, since $|j|,p+2p_T\le\rho$, $\lambda\ge0\ge\mu$ and
$\lambda\le m/(\kappa r)$. In particular no local density bound enters.

\subsection{Existence on the intervals used below}
For smooth compact shells away from the axis with $2m/r<1$, the polar
problem has a unique smooth local solution. It continues across any finite
endpoint if the support stays away from the axis, momentum stays bounded
and $1-2m/r$ stays uniformly positive. Smooth data in a common compact
box give continuous dependence on each such compact regular interval.

To see this, form $X[g]$ from a trial density $g$ using the constraints
and the formula for $q$, without differentiating in time. Enlarge the
support box within $r>0$ and cut off the field outside a neighbourhood
of the support. At the outer radius $R$ use
$\mu(R)=\tfrac12\log(1-2m(R)/R)$. On bounded phase $C^j$ sets with a
fixed positive margin, the field is Lipschitz in that norm. Indeed the
moment and radial integrals are bounded linear operations between smooth
algebraic substitutions. For $j\ge1$ the highest derivatives occur only
linearly, giving a bound $C_j(1+\|g\|_{C^j})$ with lower norms fixed.

Start with the constant time extension of the data. Transport the data
at each iteration by the preceding field. On a short interval the iterates
stay inside the cutoff and have $C^1$ norm at most $2(1+\|f_0\|_{C^1})$.
Indeed this trial bound controls the field and its derivative, so the
gradient grows by at most $\exp(t\|DX\|_\infty)$. Transport also bounds
the time derivative, preserving half the initial margin for short time.
Successive supremum differences satisfy
$D_{n+1}(t)\le C\int_0^t D_n(s)\,ds$ by integration along characteristics.
The factorial bounds give uniform convergence. At order $j\ge2$, with
$U_n=\|f_n\|_{C^j}$, differentiated transport gives
\[
 U_{n+1}(t)\le U_0+C_j\int_0^t(1+U_{n+1}+U_n)\,ds.
\]
The top field derivative multiplies only a first derivative. Taking finite
maxima and applying Gronwall gives uniform bounds by induction. The next
spatial bound and transport give compactness of each derivative. The limit
solves transport, which also supplies all time derivatives. The difference
estimate gives uniqueness. At order $j$ the difference of fields multiplies
the gradient of the fixed comparison solution, costing one more derivative
of that solution. Gronwall and subdivision give the stated dependence.

To recover the Einstein equations, use $XE=-qw^2/E-c\mu_r w$ and the
divergence of $X$ to integrate transport:
\[
 (m_r)_t+(4\pi r^2 cj)_r=-4\pi r^2[c(\lambda_r+\mu_r)j+q(\rho+p)]=0.
\]
Here $\lambda_r+\mu_r=4\pi r e^{2\lambda}(\rho+p)$. The central flux
vanishes, so $m_t=-4\pi r^2 cj$ and $\lambda_t=e^{2\lambda}m_t/r=q$.
The total mass is constant. Geodesic transport gives stress conservation:
integrate the geodesic derivative of $p_\alpha Y^\alpha$ against $f$ and
the invariant mass shell volume for each compactly supported test field $Y$.
Here $p_\alpha$ denotes covariant momentum. To see invariance, use the
Hamiltonian $g^{\alpha\beta}p_\alpha p_\beta/2$ in cotangent coordinates.
Its flow has zero divergence by equality of mixed derivatives and
preserves the Hamiltonian. Restricting canonical volume by a delta
factor at energy $-1/2$ on the future branch gives the shell volume:
integration in $p_t$ supplies the factor $1/p^t$. Thus the integral
vanishes by transport and equals the stress paired with $\nabla Y$. The Einstein
residual in mixed indices now has only two equal angular entries $P$.
Its radial divergence is $-2P/r$, so the contracted Bianchi identity gives
$P=0$.

Finally, the continuation hypotheses bound all moments pointwise since
transport preserves $\|f\|_\infty$. Finite speed bounds the outer radius.
In coordinates $(r,\Theta,L)$ the field has bounded first phase derivatives:
differentiate the integral in \eqref{curl} only at its endpoint, and use
$\dot r=c\tanh(\Theta-J)$ with $J_r=b$. Both changes of coordinates have
bounded first derivatives on the occupied box. Differentiated transport
therefore bounds the original gradient. The higher order inequalities
above apply with the solution in both slots. This gives a uniform local
restart time, proving continuation. Time reversal changes $w,j$ to $-w,-j$.

\subsection{From outward escape to completeness}
Suppose the solution continues for all $t\ge0$ and eventually all matter
lies outside $r=\gamma t$ for some $\gamma>0$. Then $B_i(0)=O(t^{-i})$.
The interior is flat after a change of time. Use instead
$J_0=\int_0^r b\,ds$, which vanishes throughout this core. Since $a(t,0)=0$,
the integral in \eqref{curl} becomes $-\int_0^r(a_s-b_t)\,ds=O(t^{-2})$.

For any causal geodesic put $\ell^2=\sigma+L/r^2$, with $\sigma=1$ for
unit timelike motion and $0$ for null motion. If $L>0$ the geodesic
cannot meet the axis. The same differentiation with $\Theta_0=\theta+J_0$
gives
\[
 \frac{d}{dt}\log(\ell\cosh\Theta_0)
 =\frac{cL(\tanh\Theta_0-\tanh\theta)}{r(\sigma r^2+L)}+O(t^{-2}).
\]
The displayed term vanishes in the core and elsewhere is bounded by
$|J_0|/(\gamma t)=O(t^{-2})$, since $J_0=J(r)-J(0)$ and
\eqref{moments} applies with $\kappa=1/2$ once $\gamma t>4M$.
Since $|\tanh|\le1$, the corrected logarithm differs from $\log E$
by at most $|J_0|$. This also works on
radial timelike segments. For radial null motion of sign $s=\pm1$ the
frame energy satisfies $d\log E/dt=-sa-\lambda_t$. Adding $sJ_0$ to
$\log E$ leaves derivative $-s\int_0^r(a_x-b_t)\,dx$. The corrections
vanish at central crossings. The central observer has lapse tending to one.

No geodesic ends at finite coordinate time: finite speed confines it to a
compact spatial set. In regular Cartesian coordinates the geodesic equation
bounds $|d\log p^t/dt|$ there by boundedness of the coordinate velocities.
At late times the integrable estimates bound $E$ and hence $p^t=e^{-\mu}E$.
This proves future causal geodesic completeness. It also shows that the
polar future covers the whole future in the maximal Cauchy development.
Indeed finite coordinate speed makes the initial slice Cauchy in the
polar solution, including a short past collar. In the maximal development
extend a timelike geodesic backwards from any future point to that slice.
Its forward continuation lies in the embedded polar solution by geodesic
uniqueness and completeness. The reversed argument covers the past.
The energy bound is uniform for the
compact family of matter labels. Their speeds therefore stay uniformly
below one, whereas $c\to1$ uniformly. Every outgoing radial light ray
eventually overtakes the matter and reaches Schwarzschild null infinity.

\section{Flight through crossings}
We estimate one group on its approach. Later we apply the same estimate
to a single band within it. In the second application the other bands
count as external matter. This change determines the second logarithm
in the initial positions.

Use reversed time $\tau=N-t$, after translating $t$ to start at zero.
Reverse $w,j$ as well. Thus $V,\theta,J,\Theta$ also change sign.
Primes denote derivatives in $\tau$, so the
infalling particles have positive reversed velocity. Give each particle
of the observed group a fixed speed label $u$ with
$\eta\le1-u\le2\eta$. Its reference measure $d\alpha$ has speed
marginal $dH=h(u)\,du$ with $0\le h\le C/\eta$ and
$H(u)=\int_0^u h(z)\,dz$. Write $m_0=H(1)$. Define
\begin{align*}
 C_H(u)&=H(u)/u^2+m_0-H(u),\\
 G_H(u)&=2H(u)+\int_u^1[u(z+1/z)+1-u^2]\,dH(z),\\
 D_H(u)&=(1-u^2)C_H(u)-G_H(u).
\end{align*}
The two terms of $D_H$ account respectively for acceleration and the
difference between corrected speed and coordinate speed.

\begin{lemma}\label{flight}
Assume regular polar evolution, bounded total mass and bounded angular
momenta. Let $N\asymp X$ and fix $d_0>0$. Suppose all external particles
lie at $s\ge4d_0X$ when $\tau\le2d_0X$. At all times require
$1-V_s^2\le C\eta$ for external particles at $s\ge d_0X/2$.
At $\tau=N$ suppose, label by label,
\[
 r=uN+AD_H(u)\log N+Y,\quad |Y|\le C B,\quad B\ge1,
\]
\[
 \theta=\operatorname{arctanh}u+O(N^{-1}),\qquad
 dm=A(1+O(N^{-1}))\,d\alpha.
\]
For small $\eta$ there is a fixed $H_*$ such that on every such interval
from $N$ down to $\tau\ge H_* B$,
\begin{equation}\label{restart}
 r=u\tau+AD_H(u)\log\tau+Y+\int_N^\tau F(x)\,dx
 +O\left(\eta+\frac{B+\log\tau}{\tau}\right),
 \qquad F=-2\int_{\rm ext}\frac{dm}{\max(\tau,s)}.
\end{equation}
The integral is bounded and common to all observed particles. The
rapidity and relative mass estimates hold with $\tau$ replacing $N$.
Constants depend only on the indicated bounds, $I,d_0$ and the comparison
of $N$ with $X$. In particular $Y$ enters with coefficient one.
No bound on the spatial density or on derivatives of $Y$ is required.
\end{lemma}

\begin{proof}
Put $e(\tau)=\sup|r-u\tau|$ over the group. Assume provisionally
$e\le K_0(B+\log\tau)\le\tau/4$, so $\tau/2\le r\le5\tau/4$.
Take $H_*$ large enough that $r\ge4M$. By \eqref{moments},
$|J|=O(1/\tau)$ and $|\Theta'|=O(1/\tau^2)$. Integration gives the
claimed rapidity estimate for both $\Theta$ and $\theta$. In the mass
weight $e^{-\lambda}\ell\cosh\theta$ the logarithm of the last factor
is Lipschitz with constant one as a function of rapidity. This proves the
relative mass estimate. Since $\operatorname{sech}^2\theta$ stays within
a bounded factor of $1-u^2$, we have
$|W-u|+|V-u|=O(\eta/\tau)$ for $W=\tanh\Theta$.

For the leading terms use \eqref{constraints}, \eqref{current} and
\eqref{curl} outside the observation radius:
\begin{align*}
 \lambda&=m/r+O(r^{-2}),& -\mu&=B_1+\int_{s>r} V_s^2\,dm/s+O(r^{-2}),\\
 J&=\int_{s>r} V_s\,dm/s+O(r^{-2}),&
 \Theta'&=-B_2+\int_{s>r}(1-V_s^2)\,dm/s^2+O(r^{-3}).
\end{align*}
Replacing metric factors by one costs $O(B_i/r)$ in each integral.
The angular pressure term costs $O(r^{-4})$ since $L/(s^2 E^2)=O(s^{-2})$.
In particular $B_2$ cancels the unit term in the exterior integral
for $\Theta'$. For the position use
\[
 W-r'=u(\lambda-\mu)+(1-u^2)J+O(\tau^{-2}),
\]
by expanding $c\tanh(\Theta-J)$ at $c=1$, $J=0$.
These formulas give the following integrands
against $dm$. The errors after integration are respectively $O(\tau^{-3})$
and $O(\tau^{-2})$:
\[
\begin{array}{c|cc}
 &s\le r&s>r\\ \hline
 -\Theta'&1/r^2& V_s^2/s^2\\
 W-r'&2u/r &[u(1+V_s^2)+(1-u^2)V_s]/s .
\end{array}
\]
Here we used $W-u=O(\eta/\tau)$ only in coefficients already of order
$1/\tau$ in the second row.

For observed matter replace $dm,V_s,r,s$ by $A\,d\alpha,z,u\tau,z\tau$,
where $z$ labels the integration particle. Keep the original column for
now. By differentiation the errors in row $i$ of scale $\tau^{-i}$
($i=2$ for the first row) are $O((1+e)\tau^{-i-1})$.
To switch columns according to speed, an inverted pair must satisfy
$|z-u|\le2e/\tau$. Its possible partners have reference mass at most
$C\min(1,e/(\eta\tau))$. In the first row the difference after scaling
is $u^{-2}-1=O(\eta)$. Multiplication by $1-W^2$ therefore bounds the
cost in $W'$ by
\[
 C\eta^2\tau^{-2}\min(1,e/(\eta\tau))\le C\eta e/\tau^3.
\]
Replacing $1-W^2$ by $1-u^2$ costs a further $O(\eta/\tau^3)$.
In the second row the scaled difference is
\[
 u(z+1/z)+1-u^2-2=(z-u)(u-1/z).
\]
Even charging the whole mass now costs only $O(e/\tau^2)$. Estimating
the columns separately loses the factor $|z-u|$ and risks a logarithmic
error in position.

For external matter $\max(r,s)\ge d_0X$ by separation or $r\ge\tau/2$.
Thus the first row costs $O(\eta/X^2)$ in $W'$. In the second row the
numerator is $2+O(\eta)$ in either column, even for outgoing external
matter. For $\tau\le2d_0X$ both maxima in replacing $r$ by $\tau$ equal
$s$. Otherwise the change of reciprocal is $O(e/\tau^2+\eta/X)$.
This leaves exactly the common term $F$ in $r'$, with $|F|\le C/X$.
Integrating the speed-ordered columns gives
\begin{align*}
 W'&=-A(1-u^2)C_H(u)/\tau^2+O(\eta(1+e)/\tau^3+\eta/X^2),\\
 r'&=W-AG_H(u)/\tau+F+O((1+e)/\tau^2+\eta/X).
\end{align*}
The first leading term integrates to
$A(1-u^2)C_H(u)(1/\tau-1/N)$. The $1/N$ term and $W(N)-u$ cost
$O(\eta)$ in position. The remaining terms give $AD_H(u)/\tau$ in $r'$.
The double integral of the acceleration error at $x$ has weight
$x-\tau\le x$. External errors cost $O(\eta N^2/X^2+\eta N/X)$.
For the rest use
\[
 \int_\tau^\infty (B+\log x)x^{-2}\,dx=(B+1+\log\tau)/\tau.
\]
This proves \eqref{restart} with error bounded by
$C[\eta+(1+K_0)(B+1+\log\tau)/\tau]$ independently of $K_0$ apart
from the displayed factor. Choose $K_0$ more than twice the bound for
the leading displacement divided by $B+\log\tau$, including the common
integral and $C\eta$. Then increase $H_*$ so the error improves the
trial estimate and $K_0(B+\log\tau)<\tau/4$ for $\tau\ge H_*B$.
Continuity from $N$ closes the proof. The only estimate on mass in
a shrinking interval used the speed marginal $h$, not the radial
marginal. Thus concentrating the offsets at each speed leaves the
constants unchanged as long as the same bound on $|Y|/B$ holds.
This conclusion concerns the estimates on a regular interval, not
a uniform local existence time for increasingly concentrated data.
\end{proof}

\section{Selecting a band by changing the amplitude}
Give the successive groups of the mass construction distinct travel times
$T_0=c_0T$, with the constants $c_0$ increasing in
$(1+\varepsilon/3,1+2\varepsilon/3)$. Within one group the leading
delay is almost independent of speed. We subtract that common delay on
the clock used for the proof. The remaining delay selects a main band.

Measure each band in units of mass, multiplying its prescribed share by
$M_{\rm ref}$. Use the group's speed measure $dH$ and write $D=D_H$.
The relevant scale and slope are
\begin{equation}\label{slope}
 S=\eta^2\log T_0,\qquad
 d(u)=\frac{D(u)/u+2m_0}{\eta^2}
 =\frac{(u^{-3}-3/u+2)H(u)+\int_u^1(2-z-1/z)\,dH(z)}{\eta^2}.
\end{equation}
Choose $0<\zeta<1$ with $\sqrt{1+\zeta}<1+\varepsilon$.
Use disjoint intervals in $s=(1-u)/\eta\in(1,1+\zeta)$ with smooth
density bumps positive and analytic inside and flat at the ends.
For example, normalize $\exp(-1/[(s-l)(r-s)])$ on $(l,r)$.
Fix the intervals before choosing $\eta$. Then $h\le C/\eta$.
Both kernels in \eqref{slope} vanish to second order at one, so $d$ is
bounded uniformly in $\eta$ and the mass parameters.

\subsection{Separating the slopes}
Within this group list the design amplitudes as $a_1<\cdots<a_n$.
In increasing $s$ place the corresponding pairs in that order, followed
by the background. A pair consists of a main band and its auxiliary
band when present. The preliminary group has only background. For it
take $Z=0$ and omit the pair construction. Its shift $-Ad$ still has
no atoms by the argument below since $A$ stays bounded away from zero.
Differentiation gives
\[
 d_s=\frac{3(1-u^2)}{\eta u^4}H(u)
 -\frac{(1-u^2)^2}{\eta^2 u^3}\,\eta h(u).
\]
The coefficients of $H$ and $\eta h$ are bounded for $u>1/2$, and
the first is at least three. For groups with targets choose $b>0$ below
one quarter of the least limiting group mass as $\nu\downarrow0$.
Keep at least $b$ in each such background. Thus a vacant interval of
length $L_0$ between pairs increases $d$ by at least $3bL_0$.
On a pair of total span $w_0$ and mass $m_{\rm pair}$ the variation
is at most $C(m_0w_0+m_{\rm pair})$, by integration.

For each group with targets reserve gaps of length $L_0>0$ first.
Take $(n+1)L_0<\zeta/2$ so there is room for all pairs and the
background. Put $g=3bL_0/2$. If $n\ge2$,
let $\Delta$ be the least adjacent amplitude gap and take
$0<h_0<g\Delta/40$. For $n=1$ any fixed $h_0>0$ suffices.
Make the variation on each pair less than
$\min(g/2,h_0/(1+\operatorname{diam} I))$ by choosing small spans,
then small positive main masses, then small $\nu$. There are only
finitely many requirements, and auxiliary masses are at most
$3\nu M_{\rm ref}/2$. These choices use the integrated variation bound,
not the peak density, which can grow as the spans shrink. Fix the
intervals now. The midpoint values $q_i$ of $d$ on successive main
bands increase by at least $2g-g/2-g/2=g$, uniformly on $Q$.
For one pair we need only the variation bound within that pair.

Choose lines $l_i(A)=\beta_i+(a_i-A)q_i$ with $\beta_1=0$ and adjacent
intersections at $(a_i+a_{i+1})/2$. At $A=a_i$, for $j>i$,
\[
 l_j(a_i)-l_i(a_i)=\sum_{k=i}^{j-1}(q_{k+1}-q_k)
 \left(\frac{a_k+a_{k+1}}2-a_i\right)\ge g\Delta/2.
\]
For $j<i$ sum the reversed differences. To realize these lines use the
following offsets $Z$:
\[
 Z=\begin{cases}
 \beta_i+a_i d(u)&\text{on main band }i,\\
 \beta_i+a_i d(u)-h_0 z&\text{on auxiliary band }i,\\
 Z_0&\text{on the background}.
 \end{cases}
\]
Here $z$ has an independent smooth probability density in $(0.9,1.1)$.
For groups with targets take $Z_0$ above every $l_i(A)+Ad(u)+20h_0$, possible by boundedness,
or zero in the preliminary group. At $a_i$ the main shift $Z-Ad$ equals
$\beta_i$. Its auxiliary precedes it by $h_0z$. All other shifts exceed
$\beta_i+17h_0$: replacing $q_j$ by $d(u)$ costs less than $h_0$.

At fixed $\eta$ the shift law has no atoms except possibly on a main
band at its own amplitude. Indeed $d$ is analytic inside each band and
$d_s$ has positive limit at the fast endpoint, where $H$ includes that
band. Thus each level set inside is discrete. The independent variable
$z$ handles the auxiliary band even at resonance. These conclusions
apply to limiting laws along convergent sequences of amplitudes and mass
parameters. The densities and shifts converge on fixed label intervals.
If intervals of shrinking length carried a fixed positive mass, a
subsequence of their centres would converge by boundedness. Each closed
neighbourhood of the limit would have at least that mass by weak
convergence, giving an atom.

\subsection{Initial positions}
Write $D_i$ for the coefficient computed with main band $i$ alone.
Independently add smooth probability densities in $|y|<\delta\le1$ and
in a fixed compact subinterval of $1<L<2$. Together with $dH$ and the
optional $z$ density these give $d\alpha$. Set
\begin{align}
 r&=uT_0+uSZ+P(u)\log S+y, & w&=-u\sqrt{(1+L/r^2)/(1-u^2)},\label{positions}\\
 P(u)&=a_i(D_i-D)(u)\quad\text{on main band }i, &P&=0\quad\text{elsewhere}.\notag
\end{align}
Push $d\alpha$ forward and divide its density by $4\pi^2E$. For fixed
$z$ the inverse recovers $u=-w/E$ and then $y$ by subtraction.
Its absolute Jacobian is $(1+L/r^2)/E^3$. Flat endpoints give a smooth
profile after integration in $z$ and summation, continuous in smooth
norms on $Q$ for fixed $T$. No term uses the actual amplitude $A$.
Equation~\eqref{ray} therefore gives exactly $A\,d\alpha$ initially
in the sense of transported labels, and $M=A M_{\rm ref}$.

For small $\eta$ and then large $T$, \eqref{shell} follows from
$r/T=c_0u+o(1)$. Initial energies are bounded independently of $T$.
Their ratio is at most $(1+O(T^{-2}))\sqrt{1+\zeta}$ by the formula
for $w$. The initial compactness is at most $2M/T$. The constraints
give a regular flat core and a Schwarzschild exterior, with no trapped
or marginal round sphere since $1-2m/r>0$.

\subsection{Why two logarithms enter the positions}
Take a sequence $T\to\infty$ with $\eta$ fixed. Pass to a subsequence
on which $A$ and the mass parameters converge. If $A\to a_i$ in this
group, set $\beta=\beta_i$. Otherwise set $\beta=0$. Use the clock
\[
 T'=T_0+2Am_0\log T_0+S\beta,\qquad \tau=T'-t.
\]
We compute on regular intervals satisfying the separation hypotheses of
Lemma~\ref{flight}. The next section supplies those intervals.
By \eqref{slope} the initial position equals
\[
 uT'+AD\log T_0+uS(Z-\beta-Ad)+P\log S+y.
\]
Changing $\log T_0$ to $\log T'$ costs $O(\log T/T)$. Thus the first
flight uses $N=T'$, $X=T$ and $B=1+S$. At $\tau=CS$ for fixed large $C$,
\begin{align*}
 r&=u\tau+AD\log\tau+uS(Z-\beta-Ad)+P\log S+y+b_1+R_1,\\
 |b_1|&\le C_1,\qquad |R_1|\le C_1(\eta+C^{-1})+o_T(1).
\end{align*}
Here $b_1$ is common and $C_1$ is independent of $C,\eta$ since
$(1+S+\log(CS))/(CS)=C^{-1}+o_T(1)$. Choose $C>2H_*$ also above twice the
uniform bound for $1+|Z-\beta-Ad|$. The reversed speed satisfies
$V=u+O(\eta/(CS))$, so the free travel time from this slice obeys
\begin{equation}\label{clockone}
 r/(S|V|)=C+Z-\beta-Ad+o_T(1).
\end{equation}
If $A\to a_i$, the corresponding free arrival values of $\tau/S$ tend
to zero on main band $i$. They lie in $[0.8h_0,1.2h_0]$ on its auxiliary
and below $-9h_0$ on all remaining bands for large $T$.

Now restrict to main band $i$ in this case. Put $p=(a_i-A)S$ and
$B=1+|p|=o(S)$. To restart with this band alone subtract
$uCS+AD_i\log(CS)$ from its position. The result is
\[
 up\,d+y+b_1+R_1+A(D-D_i)\log C+(A-a_i)(D-D_i)\log S.
\]
Indeed the coefficient of $\log S$ is
$A(D-D_i)+a_i(D_i-D)$. The last term divided by $B$ is
$O(\log S/S)$ even for unbounded $p$.
By \eqref{slope}, $D-D_i=-2(m_0-m_i)+O(\eta)$ with $m_i$ the main
band mass. Put $\Delta=D-D_i$ and $m_b=m_0-m_i$.
After removing the common shift $-2Am_b\log C$, the two logarithmic
terms have sum
\[
 A(\Delta+2m_b)\log C-p\Delta\frac{\log S}{S}.
\]
Its absolute value is at most
$C_3(\eta\log C+|p|\log S/S)$ with $C_3$ independent of $C$ and the
mass parameters. The second summand vanishes at $p=0$ and is
$o_T(|p|)$ uniformly for nonzero $p$, even when $p\to0$.
Without $P\log S$, even a single slower background of mass $m_b$
and no other bands leaves $a_i(u^{-2}-3)m_b\log S$ at resonance.
On a fixed main interval $[u_-,u_+]$ its oscillation is
$a_i m_b(u_-^{-2}-u_+^{-2})\log S$, which diverges at fixed $\eta$.

The first flight gives rapidity and relative mass errors $O(1/(CS))$.
The restart offset is bounded by a constant times $B$ for fixed $C$,
uniformly in small $\eta$. Restriction to the main band preserves the
speed density bound because it only removes mass. Neither step requires
a bound on the spatial density at the restart.
Apply Lemma~\ref{flight} with $N=CS$, $X=S$ and all other bands external.
Include the constant part of the $\log C$ term, $b_1$ and the new common
integral in $b_2$. For $\tau\ge H_*'(C)B$ we obtain
\begin{align}
 r&=u\tau+AD_i\log\tau+up\,d+y+b_2+R_2,\label{clocktwo}\\
 |b_2|&\le C_2(C),\qquad |V-u|\le C_2(C)\eta/\tau,\notag\\
 |R_2|&\le C_1/C+C_2(C)\left(\eta+\frac{B+\log\tau}{\tau}\right)+o_T(B).\notag
\end{align}
The original offset enters \eqref{restart} unchanged. This explains why
$C_2(C)$ does not multiply $C_1/C$.

If $|p|\to\infty$, take $\tau=C_4|p|$ with $C_4$ large and fixed.
Then $r/(|p||V|)=C_4+\operatorname{sgn}(p)d+o_T(1)$, an atomless
limiting law after fixing the sign along a subsequence.
If $|p|\le1$, take $\tau=H\ge2H_*'(C)$. Since $D_i=-2m_i+O(\eta)$,
the radius differs from $H-2Am_i\log H+b_2$ by at most
\[
 \delta+C_1/C+C_2(C)(2+\log H)/H
 +O_C\big(\eta(H+\log H)+|p|\big)+o_T(1).
\]
Thus for any prescribed positive width first increase $C$, then $H$,
then decrease $\eta,\delta$ and the bound on $|p|$, and finally increase
$T$. The centre lies in $[H/2,2H]$ for sufficiently large $H$.

\section{When the particles pass through and escape}
An arrival distribution without atoms does not by itself control the
density. Instead we bound the time any particle spends near the centre.
Only a small part of the arrival distribution can then contribute to
the enclosed mass at any one time.

\subsection{Passage on a growing scale}
Consider incoming particles starting at $r\asymp X$ as $X\to\infty$.
Suppose $1<E_-\le E\le E_+$ initially, $1\le L\le2$, and total mass
is bounded. All other matter must stay beyond $bX$ for fixed $b>0$
on the interval considered. Write $R=\sqrt X$. Assume that for every
fixed $K$ the initial mass with free travel time $r/|V|$ in any interval
of length $KR$ tends uniformly to zero. Measure time from the start
of this passage.

We claim that each particle exits $r\le R$ outwards at its free travel
time plus $O(R)$ if the interval lasts long enough. Throughout, the
compactness and relative energy changes of the incoming population tend
uniformly to zero. The estimates hold also on truncated regular intervals.

Before first entry, assume inward coordinate speed at least half the
initial frame speed in magnitude. Then $\int r^{-2}dt=O(1/R)$ by
changing variables. Equations \eqref{curl} and \eqref{moments} give
$O(1/R)$ change in rapidity including both endpoint corrections.
Since $1-c=O(1/R)$ this improves the speed bound. The time to entry
differs from the free travel time by $O(R+X/R)=O(R)$.

Choose $d_*<D_*$ with $\ell(d_*)>2E_+$ and
$\ell(D_*)<(1+E_-)/2$ for the whole angular range. Assume until first
failure a small fixed energy error, $r\ge d_*$, $2m/r\le1/2$ and
$m(t,R)\le\nu_0$ for small fixed $\nu_0$. These hold initially.
Put $\nu_* =\sup_s m(s,R)$ up to the current time. Then
\[
 B_j(r)\le\nu_*/r^j+M/\max(r,R)^j.
\]
The energy tolerance excludes $d_*$. Beyond $D_*$ the identity
$V^2=1-\ell^2/E^2$ bounds $|V|$ below. The bound on $B_1$ also bounds
$c$ below. On $[d_*,D_*]$ the centrifugal term in \eqref{curl} therefore
has a positive lower bound independent of $X$ and $\nu_0\le1$.
Choose $\nu_0$ small and then $X$ large so the curl integral costs less
than half this bound. Thus $\Theta$ increases at a fixed positive rate
during the visit. Its bounded range bounds the visit duration, even if
truncated. There is no second visit since the exit at $D_*$ points
outwards and speed cannot vanish beyond $D_*$.

The two legs between $D_*$ and $R$ each take at most $O(R)$ time.
Hence any occupant of $r\le R$ entered within the preceding $O(R)$ time.
In particular, at time $t$ every such label has initial free travel
time in $[t-KR,t+KR]$ for the same fixed $K$. No external label
contributes since $bX>R$.
Its mass weight $e^{-\lambda}E$ is at most a fixed multiple of the
initial one. The travel time hypothesis gives $\nu_*=o(1)$, improving
the compactness bound to $2\nu_*/d_*+2M/R$. To improve the energy
estimate, differentiate along the path:
\[
 \frac{d}{dt}\log(\ell\cosh\Theta)
 =\frac{cL}{r(r^2+L)}(\tanh\Theta-V)+O(B_2).
\]
The corrected logarithm differs from $\log E$ by at most
$|J|=O(\nu_*/d_*+M/R)$. The same bound controls the velocity difference.
The integral of $r^{-3}$ stays bounded by the visit estimate and the
speed bound on both outer legs. On those legs the integral of $B_2$
is $O(\nu_*/D_*+M/R)$ by integration in radius. During the visit it
is $O(\nu_*/d_*^2+M/R^2)$. In particular, even before using the
travel time hypothesis, any test particle in the same energy and angular
ranges satisfies
\[
 \left|\log\frac{E(t)}{E(0)}\right|\le C(\nu_*+M/R).
\]
Here $C$ depends on the fixed energy bounds and tolerance, not on the
starting radius, $R$ or the duration. This estimate uses only the visit
and speed bounds under the trial assumptions. It holds for any large
$R>D_*$, even when the test particle carries no mass. For the occupied
particles $\nu_*=o(1)$ therefore improves the energy bound and closes
the argument by continuity. The relative change in mass weight is also $o(1)$.

In our applications $E\asymp\eta^{-1/2}$, with small fixed $\eta$.
Thus the outward coordinate speed at exit exceeds $3/4$ with a fixed
margin. This persists during all subsequent regular polar evolution.
Indeed on a trial outward leg starting at $r_0\ge R$ with speed at
least $1/2$, we have $B_j(r)\le M/r^j$ and
\[
 \int (B_2(r)+r^{-3})\,dt
 \le 2\int_{r_0}^\infty (M/s^2+s^{-3})\,ds
 =2M/r_0+r_0^{-2}.
\]
Both endpoint corrections are $O(M/r_0)$ by \eqref{moments}.
Thus \eqref{curl} bounds the rapidity change by $O(1/r_0)$.
Since $1-c=O(M/r_0)$, this improves the speed bound. Also
$\log\cosh$ is Lipschitz and $\ell=1+O(r_0^{-2})$. Hence the
relative change in $e^{-\lambda}E$ is $O(1/r_0)$ up to any later
regular slice, even during the passage of another group.
Applied to the reversed initial shell with $R=T$, this
proves past escape. Polar continuation applies since momentum stays
bounded, radii increase and $2m/r\le2M/T$. The expanding core argument
then proves past completeness.

\subsection{Induction over the travel times}
We verify separation along the subsequences used in \eqref{clockone}.
Consider two cases: either $\operatorname{dist}(A,P)\log T\to\infty$,
or $|A-a_i|\log T\le k$ for one target, with $k$ small. In the second
case we stop at the slice $\tau=H$ of its group. These cases suffice
for different reasons. The inner window requires an estimate at every
amplitude in it. For the outer window we first let the scaled distance
tend to infinity and then obtain a fixed threshold by contradiction.
We do not classify all bounded nonzero values of $p$.

Choose $0<d_0<1/100$ so successive $c_0$ differ by more than $100d_0$.
Take $2\eta\max c_0<d_0/2$. Up to $t=T_0-2d_0T$ the group satisfies
\[
 r\ge T_0-2\eta T_0-t-O(\log T)>d_0T
\]
by finite speed. During $|t-T_0|\le2d_0T$ all later groups therefore
stay beyond $4d_0T$. Inductively each earlier group exited at its own
travel time plus $o(T)$ with outward coordinate speed above $3/4$.
It too stays beyond $4d_0T$ during this interval.

On segments of length $O(T)$ with $r\ge d_0T$, the rapidity change is
$O_{d_0}(1/T)$ by \eqref{moments} and \eqref{curl}. On earlier passages
the relative energy error is $o(1)$, including the outward leg from a
radius tending to infinity. Thus wherever an external label has
$r\ge d_0T/4$, its energy is comparable to $\eta^{-1/2}$ and
$1-V^2=\ell^2/E^2=O(\eta)$. This verifies the first flight hypotheses
with $d_0/2$ in place of $d_0$, allowing for $T'-T_0=O(\log T)$.
The argument starts with no earlier groups. Before the current interval
we use the bounds already obtained for preceding groups and the distant
estimates for all remaining groups. During it the first flight gives
$r\ge\tau/2$ down to $CS$ and bounds the momenta. On every truncated
interval these estimates keep the support away from the axis and
compactness away from one. Polar continuation thus reaches $CS$.

If the limiting amplitude misses every target in this group, apply the
passage estimate with $X=S$ to the entire group. Indeed \eqref{clockone}
has an atomless limiting law. The current label weights differ from the
design weights by relative $o(1)$, so intervals of scaled length
$K/\sqrt S$ have uniformly vanishing mass. The passage takes $O(S)$ time,
with other groups distant throughout. Continuation follows from the
passage bounds. This also treats the preliminary group alone when
$P=\varnothing$.

\subsection{Passage of the auxiliary band}
Suppose $A\to a_i$ in this group. Write $h_0$ for its timing gap.
From $CS$ down to $\tau=h_0 S/2$ the selected main band stays beyond
$h_0 S/5$. The remaining bands other than its auxiliary stay beyond that
radius even down to $\tau=-h_0 S$ if followed that long. Indeed before
first failure, \eqref{moments} and \eqref{curl} give rapidity change
and $1-c$ of order $O_{C,h_0}(1/S)$ for these distant particles.
Their position differs by $O_{C,h_0}(1)$ from motion at constant initial
frame speed from the slice $CS$. The free arrival values following
\eqref{clockone} give a strict margin. In fact, if
$q=C-r(CS)/(S|V(CS)|)$, then
\[
 r(\tau)/S=|V(CS)|(\tau/S-q)+O_{C,h_0}(S^{-1}).
\]
The selected main band has $q=o(1)$. Outside this pair, every band
in the group has $q<-9h_0$, including the auxiliaries of other targets.
Since $|V(CS)|>3/4$, the respective lower bounds are
$3h_0/8-o(1)$ and $6h_0-o(1)$.

The auxiliary, when present, has an atomless limiting law because of
the independent translation $z$. Apply the passage estimate with $X=S$
up to $\tau=h_0S/2$. Its exits occur at $\tau/S$ in
$[0.8h_0,1.2h_0]+o(1)$, leaving at least $(0.3h_0-o(1))S$ for outward
motion. It therefore reaches $r\ge h_0S/10$ by the end of this interval.
The distant estimates and passage bounds apply up to any common first
failure, so neither assumes passage of the main band.

Take $0<d_1<h_0/100$. For $\tau\le2d_1 S$ during the second flight
all external matter stays beyond $4d_1 S$. Throughout that flight,
wherever $s\ge d_1S/2$ the external labels satisfy $1-V_s^2=O(\eta)$
by their energy bounds, not by a speed estimate at the turn. This
justifies \eqref{clocktwo} on truncated intervals. Here the passage
errors need only tend to zero for each fixed $\eta$. Once the relative
energy error is below $1/2$, the initial lower bound
$E\ge c_1\eta^{-1/2}$ gives $1-V_s^2\le 8\eta/c_1^2$ at these radii,
where $\ell^2\le2$. Thus the threshold for $T$, but not this coefficient,
can depend on $\eta$. The same reasoning applies to the first flight.
After the auxiliary
exits, the radius bound $r\ge\tau/2$ for the main band and the distant
bounds permit continuation down to the indicated endpoint of that flight,
with $H$ large compared with the total mass.

\subsection{The two outcomes of the second flight}
In the inner window $|p|\le2\eta^2 k$ for large $T$. Thus at $\tau=H$
the selected main band occupies the narrow interval given after
\eqref{clocktwo}. Call it the seed. Its energy is comparable to
$\eta^{-1/2}$ and its mass is $A m_i(1+O_C(1/H))$ by Lemma~\ref{flight}.
All other radii tend uniformly to infinity. Earlier groups and this
auxiliary point outwards. All remaining particles point inwards. Apart
from the seed, the relative mass errors are $o(1)$ by the passage and
distant estimates. These assertions are uniform on $Q$ since any failing
sequence admits the convergent subsequence used above.

In the outer case $X=|p|\to\infty$ but $X=o(S)$. From $\tau=C_4X$
the main band passes by the atomless law after \eqref{clocktwo}.
All other radii stay at least a fixed multiple of $S$ during this
$O(X)$ interval by finite speed. By $\tau=-h_0S$ the main band has
reached radii at least a fixed multiple of $S$ on its outward leg.
For the remaining incoming bands of this group the scaled free travel
times from that slice are $Z-\beta_i-Ad-h_0+o(1)$ by the distant
position estimate. Their limits are positive and have no atoms.
Apply the passage estimate to their union with scale $S$, omitting this
step if the union is empty. This completes the induction because all
exits occur at $T_0+o(T)$.

After the last exit all particles escape at linear speed. Continuation
and the expanding core argument give dispersion. Compactness tends
uniformly to zero during the passages and also between them, where
the minimum occupied radius tends to infinity. This includes the past
by its separate bound. If no fixed $K>k$ gave dispersion with compactness
below $\varepsilon$ for all sufficiently large $T$, choose failures with
$K\to\infty$ and $T\to\infty$. The outer case contradicts that sequence.
This argument does not assert decay at fixed $K$. When $P$ is empty
the preliminary group alone gives uniform decay on $I$: every sequence
has a subsequence with limiting amplitude in $I$ and hence an atomless
shift law. In this case the seed parameters impose no conditions.
Take, for instance, $k=1$ and $K=2$. Otherwise choose $k>0$ below
all the finitely many upper bounds from the seed estimates below.
Increasing $K$ preserves the outer conclusion. After fixing both
constants, take $T$ large enough that distinct prescribed amplitudes
are more than $2K/\log T$ apart. Thus even the larger intervals
are disjoint, with no restriction on targets at endpoints of $I$.

\section{A regular evolution across $2m=r$}
We now use the polar seed slice as initial surface. Label each incoming
null ray by its advanced time $v$. Its intersection with the slice is
its foot. We integrate the field equations from the foot towards smaller
radii. An extra unknown $U$ lets us compute the particle acceleration
without differentiating the distribution or solving for a time derivative
of the metric.

\subsection{Coordinates and equations}
Write the metric and particle variables as
\[
 -B^2a\,dv^2+2B\,dv\,dr+r^2d\omega^2,\qquad
 a=1-2m/r,\quad q=p^v>0,\quad l=1+L/r^2.
\]
Here $B>0$ is a metric coefficient. Subscript $i$ now denotes the seed
slice. Set $v_i'(r)=1/a_i(r)$, $s=v_i^{-1}$ and $B(v,s(v))=1$.
The induced radial metric is $dr^2/a_i$. The future unit normal and
outward unit tangent have quotient components
$(1/\sqrt{a_i},0)$ and $(1/\sqrt{a_i},\sqrt{a_i})$. Thus
\[
 q_i=(E+w)/\sqrt{a_i},\qquad dq_i/q_i=dw/E
\]
at fixed $r,L$. This change is invertible. The angular second fundamental
form vanishes since the normal annihilates $r$. The momentum constraint
then fixes the radial component: the radial divergence of
$K-(\operatorname{tr}K)g_i$ is $2K^r{}_r/r$ for such data.

The inverse quotient metric has entries $0,1/B,a$ in the $vv,vr,rr$
positions. The mass shell gives
\[
 p_r=Bq,\quad p_v=-\tfrac12(B^2aq+l/q),\qquad
 d\Pi=\frac{\pi}{r^2}\frac{dq}{q}\,dL.
\]
Indeed eliminating $p_v$ gives radial measure $dp_r/p_r$, and integration
over transverse angles gives $\pi\,dL/r^2$. Define
\[
 (P,D,F)=\pi^2\int f\left(q,l/q,(l-1)/q\right)dq\,dL.
\]
Then $\pi r^2(T_{rr},-\operatorname{tr}_{(2)}T,2p_T)=(B^2P,D,F)$,
where the trace uses only the quotient metric.

Use the radial system
\begin{align}
 B_r&=4B^3P/r, & (Bm)_r&=2BD+rB_r/2,\label{radialadv}\\
 U_r&=2Bm/r^3-4B(D+F)/r^2.\label{uradv}
\end{align}
Transport $f$ at constant $L$ by the following field, with prime denoting
the derivative in $v$:
\begin{equation}\label{driftadv}
 r'=Ba/2-l/(2Bq^2),\qquad q'=qU+L/(Br^3q).
\end{equation}
The first two radial equations are the $rr,vr$ Einstein equations.
Indeed $\Gamma^r_{rr}=B_r/B$, $\Box_{(2)}r=(Ba)_r/B$ and the quotient
part of the Einstein tensor is
\[
 -2\nabla^2 r/r+(2\Box_{(2)}r/r-2m/r^3)g_{(2)}.
\]
Indeed $G_{rr}=2B_r/(rB)$ and $G_{vr}=-2Bm_r/r^2$.
Since $2T_{vr}/B+aT_{rr}=-D/(\pi r^2)$, we get
$m_r=2D+2aB^2P$. At the foot this becomes
$4\pi s^2(\rho_i+j_i)$ by $l+(E+w)^2=2E(E+w)$. Prescribe there
\begin{equation}\label{footadv}
 m=m_i(s),\qquad U=U_i=-m_i(s)/s^2+m_r/s.
\end{equation}
For $R\ge4M$ we have
$\int_{s\ge R}|U_i|\,dv\le6M/R$ since $dv\le2\,ds$ and
$0\le m_r\le2m_i'$ at the foot.

\subsection{Consistency of the extra equation}
Set $H_1=-Ba_r/2-aB_r$. We must prove
\begin{equation}\label{consistency}
 U=H_1-B_v/B.
\end{equation}
In fact $\Gamma^v_{vv}=-H_1+B_v/B$, the other quotient symbols with
upper index $v$ vanish, and $\Gamma^v_{AB}=-(r/B)\omega_{AB}$ on the
sphere. Thus \eqref{consistency} makes \eqref{driftadv} geodesic transport.
It also gives $\mathrm{Ric}^{(2)}_{vr}=U_r$ by differentiating
$-\Gamma^v_{vv}$ in $r$. The angular equation then reads
$\Box_{(2)}r/r-U_r/B=8\pi p_T$, which follows from
\eqref{radialadv} and \eqref{uradv}.

To avoid assuming stress conservation here, integrate the transport
equation itself against $\pi^2q$. Integration by parts differentiates
$q^2U+L/(Br^3)$ in $q$. Differentiating $l$ in $r$ accounts for the
term $2F/r$ below:
\[
 P_v=-BaP_r/2+(D_r+2F/r)/(2B)+2UP.
\]
Write $b=B_r/B=4B^2P/r$. Then
\[
 H_1/B=-m/r^2+2D/r-ab/2,\quad a_r=2m/r^2-4D/r-ab,
 \quad b_r=2b^2-b/r+4B^2P_r/r.
\]
Using $m_r=2D+arb/2$ and \eqref{uradv} gives
\begin{align*}
 B\partial_r((H_1-U)/B^2)
 &=(H_1/B)_r-bH_1/B-U_r/B+2bU/B\\
 &=2D_r/r+4F/r^2-2aB^2P_r/r+2bU/B=4BP_v/r.
\end{align*}
But $(B_v/B^3)_r=4P_v/r$ by differentiation of $(B^{-2})_r=-8P/r$.
At the foot $B_v=-a_iB_r$ since $s'=a_i$. Thus \eqref{footadv}
gives \eqref{consistency} there and radial integration proves it everywhere.
No step divides by $a$.

Only the $vv$ Einstein residual $Z$ remains. Stress conservation now
applies. The $v$ component of the divergence of $Z\,dv^2$ equals
$(Br^2)^{-1}\partial_r(r^2Z)$ since $g^{vv}=0$. The mixed Einstein
equation $G^r{}_v=2m_v/r^2$ follows directly from the quotient tensor
formula above. At the foot we have
\[
 m_v=a_i(m_i'-m_r)=-4\pi s^2 a_i j_i=4\pi s^2 T^r{}_v
\]
by the initial frame. Hence $Z=0$ at the foot and throughout, and
\begin{equation}\label{massfluxadv}
 m_v=4\pi r^2\int p^r p_v f\,d\Pi.
\end{equation}

\subsection{Evolution on a finite strip}
Take $R(v)\le r\le s(v)$ with positive starting width and $R>0$.
Use either an outgoing null inner edge $R'=Ba(v,R)/2$, where the product
is evaluated at the edge, or a fixed edge with $a(v,R)<0$.
At the foot $s'-r'=a_i/2+l/(2q^2)>0$. At a null edge
$R'-r'=l/(2Bq^2)>0$, and at a fixed trapped edge $r'<0$.
Thus only the foot supplies new matter. Start on a vacuum ray inside
the seed radius or use compatible data from an earlier solution.

We give the local construction since neither the density nor its
derivatives need be small. Keep the support inside a compact momentum
box with $q$ bounded away from zero. For a nonnegative trial distribution,
\[
 B^{-2}=1+8\int_r^{s(v)} P(v,x)\,dx/x.
\]
On a bounded strip away from zero radius this bounds $B$ above and below
in terms of the box and the supremum of $f$. The two remaining radial
integrations bound $m,U$. They give a drift Lipschitz in the supremum
norm of $f$. Its first phase derivatives use only undifferentiated moments.

Fix the domain by $r=R+x(s-R)$ with $0\le x\le1$. Compute the field
and the new edge velocity from the preceding distribution and edge.
Integrate this velocity for the next edge. Use the same velocity in
\[
 x'=\frac{r'-(1-x)R'-xs'}{s-R},
\]
with the preceding width. The endpoint signs persist. In these variables
the radial integrals are Lipschitz also in the edge position, since
$dr=(s-R)\,dx$ at fixed $v$. On a short step the width stays positive
and the support stays inside the enlarged momentum box.
To trace every characteristic backwards, cut off $q'$ smoothly near
the two $q$ faces of this box. Leave $r'$ unchanged. The incoming
data vanish outside a smaller box. The uniform bound on $|q'|$ keeps
their forward images away from the cutoff on a short step. Hence the
transported function extends by zero and solves the unmodified equation.

Transport the initial and foot values by each successive field.
The flow has uniformly bounded first derivatives by its variational
equation. The strict foot crossing bound gives the same estimate for
the hitting time. The two traces agree at the corner, so the transported
functions are uniformly Lipschitz even across the two branches.
Subtract two consecutive transports and integrate along one flow.
Their difference has zero incoming data and source bounded by the drift
difference times the preceding Lipschitz bound. Including the edge
equation, the sum of the new supremum differences is bounded by a
constant times the time integral of the preceding sum. Factorial
summation gives convergence, and the same estimate gives uniqueness.

The limiting field is spatially $C^1$. Along characteristics from the
corner the two first derivatives agree by compatibility and uniqueness
for the variational equation. For the original seed the launch corner
is vacuum. For perturbed data a smooth collar supplies the jets. At a
restart the transport equation and radial integrals determine all corner
derivatives from the preceding solution and smooth foot data. Each next
spatial derivative of the field uses at most one fewer derivative of $f$.
Induction gives smoothness, with time derivatives from the equations.
For nearby data the difference estimate adds the initial, foot and edge
data differences. The variational equations then give smooth continuous
dependence by subdivision on finite strips with strict margins.

Consequently bounded $q,q^{-1},L$ on the support and a positive lower
radius suffice for continuation on finite strips while the edge signs
persist with strict margins. Indeed transport preserves the supremum
bound, and the derivative estimates above stay finite successively.
The width cannot first vanish: at contact $s'-R'$ equals $a_i/2$ for
the null edge and $a_i$ for the fixed edge. To switch to a fixed trapped
edge we restrict the starting trace to its exterior.

\section{Trapping the seed and the later arrivals}
We first follow an outgoing light ray inside the seed. The seed crosses
this ray before the ray can move far. We then find a trapped sphere
outside the ray. The estimates for later arrivals must not depend on
the time between shells.

Fix a total mass bound $M_0$, an angular momentum bound $L_+$ for $L$,
and fixed comparison constants in $E\asymp\eta^{-1/2}$ on the seed slice.
These constants can be fixed before $\eta$. Initially $1-u^2$ lies
between $\eta$ and $4\eta$. On the seed, \eqref{clocktwo} changes
$u$ by at most $\eta/4$ once $H>4C_2(C)$. Hence
$|V^2-u^2|\le\eta/2$, so $\eta/2\le1-V^2\le 9\eta/2$.
Since $1\le l=1+L/r^2\le2$ for large $H$, we obtain
$2/(9\eta)\le E^2=l/(1-V^2)\le4/\eta$. For all other labels
the relative energy change tends to zero for each fixed $\eta$ as
$T\to\infty$. Thus only the threshold for $T$ depends on the rate
of convergence in the passage estimate.
Take $m_*>0$ below half the least main mass multiplied by $\min I$.
Take $H$ large enough that the relative mass error in
Lemma~\ref{flight} at $H$ is below $1/2$. Integrating over the main
band gives seed mass greater than $A m_i/2\ge m_*$. Its radii lie
between $H/2$ and $2H$ since the centre is $H+O_C(1+\log H)$ and
we impose a fixed diameter bound below. All other particles start
beyond $X\to\infty$.
Put $b=m_*/2$ and $r_0=b/4$. Set $v=0$ at a vacuum foot just inside
the seed. The inward segment of this ray lies in the flat domain of
dependence of the empty ball. Start the outgoing null edge at $R(0)=b/2$.

\subsection{Estimates independent of the delay}
The radial equation gives $m_r=-4\pi r^2\int q p_v f\,d\Pi$.
Together with \eqref{massfluxadv} this gives on the moving edge
\[
 \frac{dm}{dv}=4\pi r^2\int p_v(p^r-Baq/2) f\,d\Pi.
\]
The second factor is $-l/(2Bq)$. Where $a\ge0$ we have $p_v<0$,
so the mass cannot decrease there. Where $a<0$ it exceeds $r/2$.
Thus the edge mass stays nonnegative. On a fixed trapped edge
$m>r/2$ by definition. By \eqref{radialadv}, on either strip,
\begin{equation}\label{weightedmass}
 0<B\le1,\quad 0\le Bm\le M_0,\qquad
 \int_r^{s(v)}(2BD+xB_x/2)\,dx\le M_0.
\end{equation}
Indeed $Bm$ increases radially from a nonnegative value to $m_i(s)\le M_0$.
Since $B(s)=1$, the term $xB_x/2$ gives $1-B\le2M_0/r$.
Integrating \eqref{uradv} with $0\le F\le D$ gives
\[
 |U-U_i|\le\int_r^\infty 2M_0 x^{-3}\,dx
 +\frac{8}{r^2}\int_r^{s(v)}BD\,dx\le\frac{5M_0}{r^2}.
\]
This uses the bound on $Bm$, not on $m$ alone.
Since $-M_0/R\le R'\le1/2$, choose
\[
 0<v_*<\frac{b}{8(1+M_0/r_0)}.
\]
Then $r_0<R<3b/4$ up to $v_*$ on every regular interval.

Classify the particles by the sign of $w$ at their feet. For large
$H,X$ we have $a_i\ge1/2$. On incoming labels $E+w=l/(E+|w|)$,
so $q_i\asymp\sqrt\eta$. On outgoing labels $q_i\asymp\eta^{-1/2}$.
Use the trial bounds
\[
 B\ge1/2,\qquad q\le Q_0\sqrt\eta\quad\text{for incoming labels},
 \qquad 1/2\le q/q_i\le2\quad\text{for outgoing labels}.
\]
For $2Q_0^2\eta<1$, equation~\eqref{driftadv} gives
$-r'\ge l/(4Bq^2)$ on incoming labels since $a\le1$. Thus
$dv\le4Q_0^2\eta|dr|$. The angular contribution to $d\log q$ is at
most $4L|dr|/[r(r^2+L)]=2\,d\log(1+L/r^2)$ along this inward path.
Using the integrated foot estimate after
\eqref{footadv} gives
\[
 |\log(q/q_i)|\le\frac{6M_0}{s(0)}+
 \frac{20M_0Q_0^2\eta}{r_0}+2\log(1+L_+/r_0^2).
\]
Choose $Q_0$ greater than twice the upper bound for $q_i/\sqrt\eta$
on incoming labels times $e^2(1+L_+/r_0^2)^2$. Take $H$ large and then
$\eta$ small so each of the first two terms is less than one. This
improves the upper bound and keeps $q$ away from zero for fixed $\eta$.

On outgoing labels, while $r\ge X$ we have $Ba\ge1-4M_0/X$.
Thus $r'>1/4$ for small $\eta$ and large $X$, preserving the radius
bound. On this leg $q^{-2}=O(\eta)$, so the angular term in
$d\log q$ integrates to at most $O(\eta L_+)\int_X^\infty r^{-3}\,dr$.
The foot term costs at most $6M_0/X$ since $s(v)$ increases from
the particle's initial radius. Integrating the remaining term with
$dv\le4\,dr$ gives
\begin{equation}\label{outq}
 |\log(q/q_i)|\le6M_0/X+20M_0/X+O(\eta L_+/X^2).
\end{equation}
Inside $X$ only incoming labels occur. There $P\le Q_0^2\eta D$ and
$B_r\le4Q_0^2\eta BD/r$. Splitting the integral at $X$ when the foot
lies beyond it, \eqref{weightedmass} gives
\[
 1-B\le2M_0/X+2Q_0^2\eta M_0/r_0.
\]
This strictly improves the remaining bounds. The estimates apply even
if either distant population is empty. They imply $m\le2M_0$ and give
continuation on each finite strip while the edge conditions hold.

\subsection{Switching to a trapped sphere}
Choose $0<\sigma<v_*/12$. Require seed diameter below $\sigma$ and start the first
ray less than $\sigma$ below the smallest seed radius. Since $v_i'\le2$,
all seed feet enter by $v_*/3$. Impose also $8Q_0^2\eta H<v_*/3$.
Every seed particle crosses the moving edge before $2v_*/3$, since
otherwise its radial displacement exceeds $2H$. No distant foot enters
by $v_*$ for large $X$. Thus the ray at $v_*$ is vacuum across the strip.
Its foot lies outside the seed and inside the gap before the distant
matter. The polar mass there equals the seed mass since the inner ball
was empty on the seed slice. The radial equation carries this value
unchanged to $b$ along the vacuum ray.
At $r=b$ we have $a\le1-2m_*/b=-3$. Both future radial null directions
decrease radius there.

Restrict now to $r\ge b$. Only incoming labels can reach $b$, with
$p^r<0$. Decrease $\eta$ so that
\[
 |a|B^2q^2\le(1+2M_0/b)Q_0^2\eta<1
\]
there. Here we used $|a|B^2\le B^2+2B(Bm)/b$ and
\eqref{weightedmass}. Thus $l+aB^2q^2>0$, so $p_v<0$ and
\eqref{massfluxadv} gives $m_v\ge0$ at $b$.
The fixed edge stays strictly trapped. The preceding bounds thus continue
for every finite $v$. The choices are compatible with \eqref{clocktwo}:
choose $v_*,\sigma,Q_0$ before the flight constants $C,H$.
In the radius estimate after \eqref{clocktwo}, first make $C_1/C$
less than $\sigma/10$. Next make $C_2(C)(2+\log H)/H$ less than
$\sigma/10$ and impose all lower bounds on $H$. Now choose
$\eta,\delta,k$ small enough for the capture inequalities and for
the remaining radius error to be below $\sigma/4$ for large $T$.
Indeed the main masses and the speed intervals in $s$ are already
fixed. The flight constants can depend on the resulting bound for
$\eta h$, but not on $\eta$ or the thickness $\delta$. With $H$ fixed,
the term $O_C(\eta(H+\log H)+2\eta^2 k)$ tends to zero for $k\le1$.
We take $2\eta^2 k\le1$ and only then increase $T$ to control the
remaining $o_T(1)$ uniformly on $Q$. The diameter is at most
$2(\sigma/10+\sigma/10+\sigma/4)<\sigma$ since the centre is common
to the band.

Let $R_{\max}$ bound the support radii on the seed slice. The last
occupied foot enters by $2R_{\max}$. By
\[
 v_f=v_*+2R_{\max}+4Q_0^2\eta R_{\max}
\]
all incoming particles have left the strip. Vacuum then extends from
$b$ to the foot or the nearest outgoing particle, whichever comes first.
This outer radius tends to infinity since $s'\ge1/2$ and $r'>1/4$ on
outgoing labels. Both mass derivatives vanish in this region. Its mass
can therefore be measured at the finite point $(v_f,b)$.

The seed crossed the moving edge before we established trapping at $b$.
No future causal curve can cross that edge outwards: for $dv>0$ the
metric gives $dr/dv\le Ba/2$, and future curves with $dv=0$ point inwards.
At the switch the fixed edge lies strictly farther out. It remains
one-way thereafter. We next relate this comparison to the asymptotic end
of the Cauchy development.

\section{The event horizon and a finite measurement of its mass}
The strip omits part of the future. We must exclude a causal path through
that missing part back to the asymptotic end. We must also distinguish
the mass of the late inner vacuum from the ADM mass outside the escaping
particles.

\subsection{Embedding the strip}
We use the maximal Cauchy development and spherical symmetry statement of
Dafermos and Rendall \cite[\S3, Proposition~1]{DR}. Our smooth constrained
data have a regular centre and one asymptotically flat end. The nonnegative
distribution has compact support in the tangent bundle since the frame
change is smooth away from the axis and the data vanish near it.
There is no closed antitrapped surface in the slice. At a point of maximum
radius on such a surface, orient the normal towards increasing radius.
The second derivative test bounds the mean curvature below by that of
the tangent round sphere, $2e^{-\lambda}/r>0$. The tangential trace of
the second fundamental form of the slice vanishes there. Thus the two
null expansions have opposite signs.

We use the future quotient described in \cite[\S3]{DR}. The initial
quotient is a half-line. Its endpoint generates the timelike centre:
each centre component meets the slice since an inextendible timelike
geodesic initially tangent to the centre stays fixed by rotations by
uniqueness. There is only one such intersection. Away from the centre,
the incoming family points towards decreasing $r$ near every regular
axis point, by local flatness and continuity of the inward orientation.
Thus an incoming ray cannot start on the centre. Its past extension
meets the slice by the Cauchy property applied to a radial null lift.
With future affine tangent $k$, the null Einstein equation gives
\[
 \frac{d^2r}{d\lambda_{\rm aff}^2}=-4\pi r T(k,k)\le0.
\]
Indeed contracting the quotient tensor formula with $k$ removes the
metric term. The initial inward derivative is negative since the slice
normal annihilates $r$ and the outward spatial derivative is positive.
It therefore stays negative. In global double-null
coordinates distinct components at one incoming coordinate would
therefore give two feet on the initial curve. This is impossible since
that coordinate is strictly monotone on the spacelike initial curve.

The seed slice is Cauchy also in the maximal development of the original
data. Indeed the polar solution extends slightly past the seed time.
Every inextendible causal curve meets the original slice. From there it
must reach the seed time within this embedded polar slab. Otherwise
finite speed in regular spatial coordinates gives an endpoint inside the
slab at the supremum of the times reached. Nor can it return to the seed
slice after leaving the slab. A past curve from a slab point that left
the image before reaching the original slice would be past inextendible
in the slab, contrary to its Cauchy property.

To embed the advanced solution, retain the polar past and the whole seed
slice. Inside the first foot include the flat future triangle $v<0$,
where $v=t_{\rm flat}+r-s(0)$ and the slice has $t_{\rm flat}=0$.
Include the regular axis there. For $0\le v<v_*$ retain $r>R(v)$,
and for $v\ge v_*$ retain $r>b$, always up to the foot. These strict
cuts give an open spacetime. A vacuum collar joins the two charts at
$v=0$ since the first foot lies strictly inside the seed. Across the
seed slice the metric and its first normal derivative agree in Gaussian
normal coordinates by the induced data. The spatial Einstein equations
determine the second normal derivative from these data and the stress.
Transport determines the first normal derivative of $f$ by transversality.
Differentiating these equations successively gives matching jets of every
order.

Every past-inextendible causal curve from the added region reaches the
seed slice. Indeed $dv\ge0$ and $dr\le Ba\,dv/2$ towards the future.
Going backwards, Gronwall's inequality keeps the distance above the
moving edge positive on finite intervals since $Ba/2$ is Lipschitz in
radius. At the fixed edge the speed is strictly negative in a collar.
Going backwards through the switch enlarges the domain. The foot bound
$r\le s(v)$ prevents escape to infinity. Positive radial variation towards
the future is at most half the length of the $v$ interval. Hence total
radial variation is finite. Angular length is finite by Cauchy--Schwarz
applied to
\[
 r^2|d\omega|^2\le B\,dv(Ba\,dv-2\,dr).
\]
Thus there is an endpoint unless the curve reaches the slice or enters
the triangle, where the same conclusion follows in Cartesian coordinates.
This proves the Cauchy property and hence the embedding by maximality.
As for the polar slab, the image contains the causal past of each of its
future points back to the seed slice. In particular a particle that leaves
through either inner cut cannot return to the image.

\subsection{A complete asymptotic end}
At late $v$ the remaining particles satisfy
$1/4<r'\le1/2-\delta_1$ for some $\delta_1>0$ at fixed data.
Indeed $Ba\le1$, $B\le1$ and $q$ has a finite upper bound. Beyond
$r=C+(1/2-\delta_1)v$ up to the foot, the metric is therefore exactly
Schwarzschild of mass $M$ with $B=1$. If all particles enter the hole,
take any $0<\delta_1<1/4$. Set
\[
 r_*=r+2M\log(r/(2M)-1),\qquad u=v-2r_*.
\]
The foot satisfies $v=r_*(s)+\mathrm{const}$ at large $s$. For every
bounded interval of $u$, points with $v=u+2r_*(r)$ thus lie inside
the outer vacuum for all sufficiently large $r$, since $2(1/2-\delta_1)<1$.
With $x=1/r$ the metric multiplied by $x^2$ becomes
\[
 -x^2(1-2Mx)\,du^2+2\,du\,dx+d\omega^2.
\]
At $x=0$ the coefficients have vanishing first derivatives in the
quotient coordinates. Thus $u$ is affine on the generators and ranges
over $\mathbb R$. This gives complete future null infinity at the
asymptotically flat end.

\subsection{The late horizon}
Write $M_f$ for the inner vacuum mass. Monotonicity at $b$ gives
$M_f\ge m_*$. Take $R_1>4M_0$ so large that $Ba/2>1/2-\delta_1/2$
for $r\ge R_1$, using \eqref{weightedmass}. For all sufficiently late
$v$, the inner vacuum contains $b<r\le R_1$. There $B_r=0$, so replacing
$dv$ by $B(v)\,dv$ gives the Schwarzschild metric of mass $M_f$.
From any $2M_f<r<R_1$ an outgoing radial light ray reaches $R_1$ in
finite advanced time since $B\ge1/2$ and $a=1-2M_f/r$ increases with
radius. Beyond $R_1$ it gains at least $\delta_1/2$ per unit $v$ on
the line $r=C+(1/2-\delta_1)v$. Once beyond that line the ray stays
in the outer vacuum with constant $u$ and reaches null infinity.
Every outgoing particle can likewise signal to infinity
since its radius grows without bound. At or below $2M_f$ the radial
null comparison forbids outward crossing. Leaving the strip cannot help
since the past of a point near the end stays in the image back to the
slice.

To check that this end detects all escape, choose $R_2$ larger than
$R_1$, $s(v_*)$ and $b$. Consider any point in the full future of the
seed slice with $r>R_2$. Its incoming ray goes back to the slice at
radius at least $r$, by strict inward decrease. The corresponding foot
therefore has $v>v_*$. The strip already contains that incoming ray
from the foot down to every radius above $b$. Uniqueness of the ray
and strict decrease of radius place the point in the strip. As
$r\to\infty$ the foot radius and hence $v$ tend to infinity. Thus
any causal curve of unbounded radius reaches a late point from which
the preceding outgoing ray reaches our conformal boundary. Conversely,
reaching this boundary requires unbounded radius. This identifies
the causal past of the end without assuming that every escaping
timelike curve itself ends at null infinity.

Here is a direct check that the omitted region contains no further
horizon in the future of the seed slice. Continue the outgoing ray
$r=2M_f$ backwards as $r=h(v)$ by $h'=Ba(v,h)/2$. It stays above
the cuts by the past comparison already proved. It cannot reach the
foot for $v\ge0$: $h'\ge-M_0/h$ alone is not enough, but
$Ba>0$ for $r>4M_0$ by \eqref{weightedmass}. Thus $h\le4M_0<s(0)$
backwards. In the flat triangle the ray reaches the axis at
$v=-2h(0)>-s(0)$, since we take $s(0)>8M_0$.

For $v\ge0$ a point of the strip escapes exactly when $r>h(v)$.
Indeed the outgoing ray from above stays above by uniqueness and
cannot cross the foot since $s'=a_i>Ba_i/2$ there. It therefore
reaches the late region. From below or on the graph, causal comparison
prevents escape. Every escaping point to the future of the slice must
belong to the image by past containment. For bounded $v\ge0$ the
closed region $h(v)\le r\le s(v)$ over a compact time interval is
compact inside the image, even at the switch. The part of the flat
triangle with $v<0$ also has no escaping sequence approaching its
missing edge at $v=0$. Indeed a signal must reach $v=0$ at radius
strictly above $h(0)$. In the flat ball $dr\le dt_{\rm flat}$ gives
$2\,dr\le dv$, also in integrated form through the axis. Thus its
starting radius satisfies $r>h(0)+v/2$. Since $h(0)>R(0)$, this
separates escaping points from the missing edge near $v=0$.
Finally a sequence with $v\to\infty$
cannot converge in the development. Otherwise a common timelike
future point of its tail has in its causal past the corresponding
feet, which run to spatial infinity. To see the contradiction, join
that point to the feet by past causal curves. Parametrize by length
in a complete auxiliary Riemannian metric. The lengths tend to infinity.
On each bounded parameter interval the curves stay in a compact ball.
A diagonal subsequence converges locally uniformly. The limit is past
causal by closedness of local causal order in convex normal neighbourhoods.
It has no past endpoint: in any small relatively compact time chart,
the local time decreases at a rate bounded below in magnitude on past
unit causal vectors, and the integrated inequality passes to the limit.
Yet the limit stays on or above the slice. This contradicts the Cauchy
property since a past continuation through the slice enters its past.
Thus the late horizon is exactly $r=2M_f$.
The one-way cuts also exclude escape for the seed and all later incoming
particles. In the notation of Theorem~\ref{prescribe}, the black hole
mass is $M_f$.

\subsection{The escaping mass}
On a ray beyond $v_f$ the particle measure of the outgoing population is
\[
 d\mathcal N=4\pi r^2 Bq f\,d\Pi\,dr.
\]
Indeed the current $\int p^\alpha f\,d\Pi$ has zero divergence by
transport, also after multiplication of $f$ by any smooth transported
label weight. The volume density in the quotient is $B$, giving the
displayed flux through $v=\mathrm{const}$. Every outgoing trajectory
crosses this ray once and none leaves through the inner cut. Integrating
the divergence between the slice and ray therefore recovers the original
particle measure with labels retained. Integrate $m_r$ from the inner
vacuum to the foot. The flux weight is $-p_v/B$, not $-p_v$,
since the number measure contains $B$ while the formula for $m_r$
contains only $q$ beside $-p_v$. Thus
\[
 M-M_f=\int_{\rm out}\tfrac12\left(aBq+\frac{l}{Bq}\right)d\mathcal N.
\]
On these labels $a,B,a_i=1+O(X^{-1})$ and $l,l_i=1+O(X^{-2})$.
By \eqref{outq}, $Bq=(E_i+w_i)(1+O(X^{-1}))$. Since
$l_i/(E_i+w_i)=E_i-w_i$, the two positive summands give weight
$(1+O(X^{-1}))\sqrt{a_i}E_i$. This compares the flux with the polar
mass on the seed slice. For no outgoing labels it gives $M_f=M$ exactly.
Otherwise let $\delta_T$ bound the relative change of the polar weights
of outgoing labels between the original and seed slices. Only earlier
groups and the selected auxiliary band contribute. The passage estimates
give $\delta_T\to0$ uniformly for these labels. In particular the fixed
$O_C(1/H)$ error for the collapsing seed never enters. Integrating the
product of the two weight ratios against the original mass measure
and dividing by $M$ gives, for an interior target $j$ in group
$\alpha$ with initial escaping share $F_j=1-U_\alpha+x_j$,
\[
 \left|\frac{M-M_f}{M}-F_j\right|
 \le F_j\left(\delta_T+(1+\delta_T)C/X\right).
\]
Here $X$ can be the common lower bound on nonseed radii over the cube
and all inner windows. Since $F_j\le1$ and $X\to\infty$, this gives
the required uniform error.

For fixed large $T$ the seed time varies continuously on the parameter
cube by the formula for $T'$. Polar continuation gives continuous data
there, locally in the parameters. Choose the first foot at the minimum
seed label radius minus $\sigma/2$. The minimum is continuous on the fixed
compact label domain: the change of the minimum is at most the
supremum of the change of the radius over those labels. This choice
also fixes the origin of $v$ continuously. A common $R_{\max}$ follows
from finite speed and bounded seed times. Fix $V>v_f$ with this bound.
On $[0,V]$ the foot solves $s'=a_i(s)$ with this starting radius.
Thus $s$ and the foot traces depend continuously on the parameters,
since $a_i\ge1/2$ there and the change to $q_i$ is smooth.

The switch occurs at the same $v_*$ for every parameter, not at a
particle crossing time. At that ray $R<3b/4<b<s$ and the entire
distribution vanishes. Thus on $[b,s]$ the restart data are zero
for matter, $B=1$ and $m=m_i(s)$ by radial integration. In particular
the discarded interval contributes no boundary data. The strict gap
between the last seed exit and the first distant foot gives vacuum
on both sides of the restart corner. Thus all matter compatibility
conditions hold there, also for nearby cube parameters. On $[v_*,V]$
the bound $a(v,b)\le-3$ forces $r'<0$ at the edge, so no matter
enters there. Finite strip dependence in the coordinate
$x=(r-b)/(s-b)$ therefore gives continuity of $m(V,b)$ at $x=0$.
Indeed $s-b$ is increasing from a positive value. At each reference
parameter the finite subdivision for continuous dependence works in
a neighbourhood by the strict margins at both edges. Its size need
not be uniform as $T$ increases.
This is $M_f$ by the vacuum calculation. We need no
interchange of the horizon limit and a parameter limit. This supplies
the remaining hypotheses of the mass inversion in Theorem~\ref{prescribe}.

\section{Stability when the gaps fill with matter}
\begin{proof}[Proof of Theorem~\ref{stable}]
Use the construction with all prescribed values equal to one. Fix a
sufficiently large $T$. Enlarge the rectangular hull of the support
slightly within \eqref{shell}. Indeed the change of $L/r^2$ across this
box is $O(T^{-2})$. The strict speed and energy margins therefore persist
when we combine the extreme values of $w$ with any allowed $r,L$.
Time reversal gives the past estimates uniformly for nearby profiles in
this box. For the future we must control particles that were absent from
the original distribution.

\subsection*{The dispersion set}
Run test geodesics from the entire box in the unperturbed metric. Use
the energy interval for this box in the passage argument. Choose a large
fixed $R$ and a small $\nu_0$ so the energy estimate with
$m(t,R)\le\nu_0$ strictly improves the energy tolerance. These choices
can precede $T$ since the initial energies have fixed bounds at fixed
$\eta$. Increase $K$ and the threshold for $T$ so that
\[
 \sup 2m/r<\min(1/4,\nu_0/R,\varepsilon/2)
\]
on the outer set. Thus $m(t,R)<\nu_0/2$ throughout. The passage proof
now needs no travel time distribution for the test particles. Its
centrifugal estimate bounds their visit to $[d_*,D_*]$, and both outer
legs have speed bounded below in magnitude by some $a>0$. Let $H_*$
bound the visit duration and $R_+$ bound the initial radii. For any
$R_1>D_*$ all tests have passed $R_1$ outwards by time
$H_*+(R_++R_1)/a$. Indeed the energy improvement prevents a first
exit from the trial range even after the outward crossing. Thus the
outgoing speed margin persists until this common time. Choose $R_1$
large enough for the outward estimate and $2M_0/R_1<\varepsilon/2$,
where $M_0$ bounds the masses in a neighbourhood of the data.
The energy lower bound of order $\eta^{-1/2}$ and the bound on $1-c$
give outward coordinate speed above $3/4$ there, with slack.

For clarity, on any compact regular polar slab the test flows from the
box have bounded energy by the Cartesian geodesic estimate. They stay
away from the axis since $E^2\ge L/r^2$ and $L$ has a positive lower
bound. Use a compact neighbourhood of these flows in the polar existence
argument. Up to the first exit of a perturbed test flow, continuous
dependence of the field and the characteristic equation give uniform
closeness to the original flows. This excludes such an exit for small
perturbations. The compactness margin persists as well. Apply this to
the finite dispersion interval. Beyond its endpoint the outward estimate
applies, and $2M/r$ at the inner support radius is below $\varepsilon$
with slack. This proves stability on the outer set locally in amplitude.

\subsection*{The collapse set}
Fix an amplitude in an inner window. Use the same test flow argument
up to its unperturbed seed time. Perturbed data there converge in smooth
norms, but they need not have an empty core up to the first foot $s_0$.
Choose a smooth radial cutoff equal to one through a collar of $s_0$
and zero before the original seed begins. Multiply the perturbed
distribution on that slice by the cutoff and solve the constraints again.
The cut data converge to vacuum. Through the collar they have the same
induced metric and second fundamental form as the actual data. These use
only the enclosed mass and local current. The lapse normalization is not
part of the induced data.

Evolve the cut data in polar coordinates for time $3s_0+3$. Continuous
dependence at vacuum applies because the free test flows have bounded
energy and positive minimum radius. The incoming ray from $s_0$ reaches
the axis during this interval since $c$ stays close to one. Neighbouring
rays do too. Use the cut solution inside that ray. Down to $b/2$ transform
a collar of rays to the advanced coordinates. At fixed polar time the
derivative of the ray radius with respect to its foot is positive by the
variational equation for $dr/dt=-c$. Thus the transformation is regular.
At the foot $v_i'=1/a_i$ gives $t_v=a_i/c$ at fixed radius, so
$B=e^{\mu+\lambda}t_v=1$ there.

The resulting ray data converge smoothly and the collar gives the corner
compatibility for the strip construction. Start the moving edge at $b/2$
as before. Uniqueness for radial integration and transport identifies
the two solutions on the retained collar. The embedding argument applies
with the regular polar triangle in place of the flat one. A past curve
inside that triangle cannot cross the incoming null side towards larger
radii by radial null comparison.

We need stability only on a fixed finite strip. In the unperturbed
metric the equation
\[
 (q^2)'=2Uq^2+2L/(Br^3)
\]
bounds both $q$ and $1/q$ until exit for test labels from compact foot
and ray boxes with $q>0$. Indeed the coefficients are bounded and the
inhomogeneous term is nonnegative. We need not compare exit times.
Choose $D$ strictly above the reference suprema of $2|U|$ and
$2L/(Br^3)$ for the allowed $L$. While both bounds persist, a label
entering with $q^2\in[c_0,c_1]$, $c_0>0$, satisfies after time $t$
\[
 c_0 e^{-Dt}\le q^2\le (1+c_1)e^{Dt}-1
\]
until it leaves the strip. Take the entry interval to contain all
nearby ray and foot data. Enlarge the resulting momentum interval
strictly for the full finite duration. On this box the strip difference
estimate keeps the two coefficients strictly below $D$ for sufficiently
close data. Thus neither coefficient nor momentum can reach its bound
first. Apply this argument first up to $v_*$. By strict separation in
the reference solution we still have $0<R(v_*)<b<s(v_*)$.
The restart need not be vacuum. In the old strip coordinate
$(r-R)/(s-R)$, restriction to $r=b+x(s-b)$ for $0\le x\le1$
is composition with an affine map whose coefficients vary continuously.
Thus the restricted traces converge smoothly. Radial integration starts
at $s$, so deleting $r<b$ changes no retained field. The preceding
solution supplies all compatibility conditions at the foot, and strict
trapping at $b$ excludes incoming data there. Repeat the estimate on
the fixed-edge strip, counting elapsed time for retained labels from
their original entry. The strict negative upper bound for $a(v,b)$
in the reference solution persists by the same finite subdivision.

In the unperturbed solution $M_f=M$. Choose a late ray with foot beyond
both $4M$ and the common support bound on the seed slice, with strict
margins. In its inner vacuum choose a sphere of radius $r_s$ with
$\max\{b,2(1-\varepsilon/2)M\}<r_s<2M$. The sphere is strictly trapped.
On the finite strip through this ray, trapping and
$r_s>2(1-\varepsilon)M$ persist with the perturbed ADM mass $M$.
To retain the whole seed slice, extend the finite construction as follows.
Run the strip slightly past the chosen ray, retaining $v<V$ for some
$V$ beyond it. Start an outgoing null ray at a seed radius strictly
between the larger of $4M$ and the support bound and the chosen foot.
Outside this outgoing ray the solution is vacuum. Indeed no timelike
characteristic can cross it outwards, and all further feet are empty.
Integration from those feet gives $B=1$ and $m=M$. Thus the outgoing
ray satisfies $r'=(1-2M/r)/2>0$. To compare it with the foot, put
\[
 x(r)=\int_{r_0}^r\frac{dR}{1-2M/R},\qquad v_0=v_i(r_0),
\]
where $r_0$ is its starting radius. Since $s'=1-2M/s$, the foot has
$x=v-v_0$ and the ray has $x=(v-v_0)/2$.

Attach the open Schwarzschild exterior of that ray for all later advanced
times, using the common vacuum region for $v_0<v<V$. This supplies the
rest of the slice. On future causal curves $2\,dx\le dv$, so the positive
gap $2x-(v-v_0)$ cannot decrease towards the past. The foot bounds it
above by $v-v_0$. Thus a past curve cannot end on the excluded ray or
its vertex. The finite variation argument above gives an endpoint on
the slice or continuation into the overlap. Conversely, the outgoing
null ray from any later foot keeps this gap constant and reaches
arbitrarily large radius. In particular the chosen foot lies in the
interior of the escaping region on the slice. In fact every point
with positive gap in the attached exterior has an outgoing null ray
with that same gap. Its radius tends to infinity since $x$ grows
at rate $1/2$. This gives escape on a neighbourhood of the foot,
not just along the slice.

We adapt the proof of Dafermos \cite[Theorem~1 and Lemma~3]{Daf} with the extension
principle of Dafermos and Rendall \cite[Theorem~1]{DR}. As in the
embedding argument the seed slice is Cauchy, with smooth compact massive
data, one asymptotically flat end, a regular centre and no antitrapped
surface. Its incoming expansion is strictly negative. The two null
fluxes and the mixed null component are nonnegative since each integrand
is a product of two nonpositive future momentum contractions times $f$.
The exterior gives nonempty null infinity. Along the incoming segment
from the regular foot to the trapped sphere, the outgoing expansion
changes sign. Thus there is a marginal sphere.

The one-ended future quotient has the bounded null chart of
\cite[\S1.1, assumption $A'$ and the discussion following it]{Daf}.
For the extension condition $\Sigma T'$, shrink the punctured rectangle
to avoid the centre. Its regular and marginal points satisfy the
hypothesis of \cite[Theorem~1]{DR}. Thus the rectangle has a common
future point in the quotient. Its missing corner lies in the compact
causal diamond between the lower corner and that point. Indeed this
diamond is the projection of the spacetime diamond between the two
compact orbits, by radial lifting. Continuity gives $r_v\ge0$ there,
and ingoing focusing gives $r_u<0$.

We detail a regularity point. The hypotheses in \cite{Daf} specify
bounded stress components. We use only local bounds from smoothness.
Indeed the focusing and mass monotonicity arguments integrate (1)--(4)
of \cite{Daf} on compact null segments and use the signs above.
The horizon comparison uses these inequalities and the extension
principle, not a stress estimate at the missing corner. For the uniform
integrals in the completeness argument, write the quotient metric as
$-\Omega^2\,du\,dv$, with $r_u<0<r_v$ in the regular region.
Since $-4r_ur_v/\Omega^2=1-2m/r$, dropping the mixed stress term
in the mass inequalities gives
\[
 \frac{4\pi r T_{uu}}{-r_u}\le\frac{-2m_u}{r-2m},\qquad
 \frac{4\pi r T_{vv}}{r_v}\le\frac{2m_v}{r-2m}.
\]
On each corresponding null segment in $r\ge R>2M$, integration
therefore costs at most $2M/(R-2M)$, since $0\le m\le M$ there.
We give the remaining argument with this larger constant in place of
the one in (10) of \cite{Daf}. Put $F=1-2m/r$, $k=r_v/F$ and $h=-r_u/F$.
Since $\Omega^2=4k(-r_u)=4hr_v$, null focusing gives
\[
 (\log k)_u=-4\pi rT_{uu}/(-r_u),\qquad
 (\log h)_v=4\pi rT_{vv}/r_v.
\]

Write $U$ for the supremum of escaping outgoing labels and $V$ for
the upper endpoint of the incoming labels. Fix an escaping ray $u_0<U$.
Suppose an interior ingoing segment at $v_0$ from $u_0$ to $b$ ends at $r>R>2M$.
Then the rectangle $[u_0,b]\times[v_0,V)$ exists and stays regular.
Indeed on its base $r\ge R$ by ingoing focusing. Starting at $u_0$,
mass decreases in $u$ while regular, so $m\le M$ prevents a first zero of
$F$. Truncate at any $v_1<V$. In this compact rectangle take the complement
of the open regular interior with $r>R$. If nonempty, it contains a
minimizer of $u+v$. Neither the base nor the escaping left edge meets
this complement. The past rectangle of the minimizer therefore lies
in the regular interior except for its top corner. The extension
principle supplies that corner if missing. By continuity there,
$r\ge r(b,v_0)>R$ since $r_v>0$ below it, and $m\le M$ by decrease
from the left edge. Thus the corner is off the centre and regular.
It lies strictly to the future of the base's left endpoint, so it is
also off the initial curve. This contradicts minimality.
Now with $C=2M/(R-2M)$,
\[
 r_v(b,v)\ge (1-2M/R)e^{-C}r_v(u_0,v).
\]
Thus $b$ escapes too. Openness at the base permits a slightly larger
$b$, so the horizon cannot contain an interior point with $r>2M$.
For this last argument one can choose $u_0$ just outside the horizon.

By \cite[(6)--(7)]{Daf}, the escaping region is regular and its
future boundary is an outgoing null ray in the regular or marginal region.
Thus the strictly trapped sphere lies outside the closure of the escaping
region. The incoming segment starts inside that region and must cross
its boundary before reaching the sphere. Radius decreases strictly
along the segment, so at the crossing it exceeds $r_s$. On the horizon
the outgoing expansion is nonnegative. Its radius therefore increases
weakly and has a finite limit by the upper bound above. Half this limit exceeds
$(1-\varepsilon)M$. This argument does not require continuity of a
horizon limit under perturbations.

The horizon continues from this crossing to every $v<V$ above it.
Suppose the supremum $w$ of its incoming labels satisfies $w<V$.
Choose a short ingoing segment ending on the horizon above the crossing.
Each outgoing ray from this segment except the last escapes by
\cite[(6)--(7)]{Daf} and hence exists through $v=w$.
They form a regular past rectangle with regular or marginal horizon edge.
Radius stays above $r_s$ by monotonicity. The extension principle fills
the corner $(U,w)$. It is interior since $r\ge r_s>0$ there.
In an open chart around it, labels below $U$ still escape and labels
above $U$ do not. Thus the boundary continues beyond $w$, a contradiction.
Thus every sufficiently late ingoing ray reaches $R$ between $u_0$ and $U$.
Normalize its affine tangent to $\partial_u$ at $u_0$. This normalization
is parallel along $u_0$ since the mixed Christoffel symbols vanish.
The affine length to $R$ is at least
\[
 \int_{u_0}^{u(R,v)}\frac{\Omega^2(u,v)}{\Omega^2(u_0,v)}\,du
 \ge e^{-C}\frac{r(u_0,v)-R}{-r_u(u_0,v)}.
\]
Indeed the ratio in the integral is the affine parameter density by
the geodesic equation, and $k(u,v)/k(u_0,v)\ge e^{-C}$.
Choose $v_*$ with $r(u_0,v_*)>R$. Along $u_0$ the radius increases,
so the outgoing mass estimate applies for all $v\ge v_*$. Thus
\[
 \log\frac{h(u_0,v)}{h(u_0,v_*)}
 \le \frac{2[m(u_0,v)-m(u_0,v_*)]}{R-2M}\le C.
\]
Hence $-r_u=Fh\le e^C h(u_0,v_*)$ on this tail.
Since $r(u_0,v)\to\infty$, the affine length diverges as $v\to V$.
This is future null
completeness in the sense of \cite[\S5]{Daf}.

The strict estimates give neighbourhoods in both amplitude and profile.
Take finite subcovers of the two closed amplitude sets and intersect the
corresponding profile neighbourhoods. Adding a sufficiently small smooth
bump positive throughout the box interior gives the last assertion.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
development and checking of the proofs, the literature search and the text.
The author accepts full responsibility for all mathematical claims and proofs.
This preprint has not been peer reviewed.

\end{document}